\documentclass[12pt,a4paper]{article}
\usepackage[margin=23mm,top=20mm,bottom=20mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\DeclareMathSizes{12}{12}{9}{7}
\DeclareMathSizes{10}{10}{8}{8}
\DeclareMathSizes{11}{11}{8}{8}
\DeclareMathSizes{10.95}{10.95}{8}{8}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Z}{\mathbb Z}

\newcommand{\pos}[1]{(#1)_+}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ball}{B}
\title{Exact Densities and Domination Numbers on Grid Graphs}
\author{Timur Bakhodirkhodzhaev}
\date{16 December 2026}
\hypersetup{pdftitle={Exact Densities and Domination Numbers on Grid Graphs},pdfauthor={Timur Bakhodirkhodzhaev},pdfkeywords={broadcast domination; exact-distance domination; disjunctive domination; integer domination; grid graphs; density},pdfsubject={Combinatorics; graph theory; MSC2020 05C69, 05C12, 05C63, 05C72; version 3.0.3; DOI 10.5281/zenodo.25299598}}
\makeatletter
\newcommand{\KeepOpening}{\begingroup
\edef\RestoreOpening{%
\interlinepenalty=\the\interlinepenalty\relax
\postdisplaypenalty=\the\postdisplaypenalty\relax
\interdisplaylinepenalty=\the\interdisplaylinepenalty\relax
\@beginparpenalty=\the\@beginparpenalty\relax
\@endparpenalty=\the\@endparpenalty\relax
\@itempenalty=\the\@itempenalty\relax
\@secpenalty=\the\@secpenalty\relax
\interfootnotelinepenalty=\the\interfootnotelinepenalty\relax}
\samepage}
\makeatother
\begin{document}
\hypertarget{grid-article}{}
\begin{center}\vspace*{-3mm}
{\fontsize{21}{25}\selectfont\bfseries
Exact Densities and Domination\\
Numbers on Grid Graphs\par}
\vspace{2mm}{\normalsize Timur Bakhodirkhodzhaev\par}
\vspace{1mm}{\normalsize\href{https://orcid.org/0009-0009-0068-8582}{\underline{ORCID}}\quad 16 December 2026\quad v3.0.3\quad\href{https://doi.org/10.5281/zenodo.25299598}{\underline{DOI}}\par}
\end{center}\vspace{1mm}
\begin{center}\small\hyperlink{grid-supp}{Technical supplement and certificates}\end{center}
\par\smallskip\begingroup\leftskip=4mm\rightskip=4mm plus 1.5em\relax\fontsize{11}{13.5}\selectfont\noindent{\fontsize{12}{14}\selectfont\bfseries Abstract}\par\smallskip\noindent
We study four local covering models on grid graphs. On the truncated square tiling we retain the exact unrestricted broadcast densities $1/2$, $1/8$, $1/6$, and $1/16$ for parameter pairs $(2,2),(3,1),(3,2),(4,1)$, the rectangular radius formula and boundary estimates, and give a $(3,3)$ construction of density $11/45$. For exact-distance domination on the ordinary square grid we give the unrestricted distance-six value $5/101$ by additive component compensation and finite exact checks. For disjunctive domination on Cartesian tori we derive a finite affine-residue formula and evaluate infinite families of widths and seam offsets. For integer-demand domination of path rectangles we give an active-face threshold law, an exact demand-two classification for both dimensions at least eleven, exact residue laws for 38 fixed rectangles at all demands at least three, and twelve all-length families. Exact corner repair and signed collars of arbitrary admissible depth give new upper constructions. The general simultaneous dimension-and-demand classification and several unrestricted density questions remain open. The earlier broadcast and demand-bound results retain their machine-checked proof materials; the additional arguments use mathematical proofs and exact finite certificates.
\par\smallskip\par\endgroup\smallskip

\begingroup\renewcommand{\thefootnote}{}\footnotetext{\normalfont \textbf{Keywords:} broadcast domination; exact-distance domination; disjunctive domination; integer domination; grid graphs; density. \par\textbf{MSC2020:} 05C69 (primary); 05C12, 05C63, 05C72 (secondary).}\endgroup

\section{Introduction}
Broadcast domination extends ordinary graph domination by allowing a transmitter to contribute a signal decreasing with graph distance. Cervantes and Harris \cite{CH2026} study this parameter on the truncated square tiling, including open questions on infinite density, finite rectangular bounds, and periodic constructions. The usual volume bound is often inadequate: overlapping signals and local constraints can force a strictly greater density. Clipped reception bounds were developed for other grids by Shlomi \cite{Shlomi}; we use that principle with the exact geometry of the truncated square tiling. Related distance domination constructions on octagonal grids appear in Carevi\'c \cite{Carevic}, and square-grid eccentricity formulas are considered in \cite{Naeem}.

Integer-demand domination on Cartesian path grids is a separate model. Here vertices carry nonnegative integer weights, with a threshold on the sum in each closed neighborhood. The integer-domination model was studied by Domke et al.\ \cite{Domke1991} and Bre\v{s}ar, Henning and Klav\v{z}ar \cite{BHK2006}. Grid-specific work includes Hare's fractional domination study \cite{Hare1994} and the fixed-width questions of Lee and Liu \cite{LeeLiu}. Fang's preprint \cite{FangStrips} gives exact all-length formulas for demand three on three-row strips and demand two on five-row strips. Those formulas concern fixed small demands and fixed strip heights; the periodicity result below instead varies the demand on a fixed rectangle. The parameter is not ordinary two-domination, Roman domination or double domination; see \cite{Bonomo} for distinctions. We obtain a uniform lower bound by a two-axis rational packing, then establish eventual periodicity of the excess over the optimal fractional slope for fixed rectangles.

The principal contributions in the first model are exact unrestricted density arguments and the rectangular and boundary-sensitive estimates below. Previously published or proposed upper constructions are explicitly attributed; their verification is not a claim of new constructions. The fractional comparison in the second model is specifically with the accessible bound in \cite{Hare1994}. No worldwide priority assertion is made for the earlier integer-demand literature.

The present revision extends the same covering study to exact-distance domination of the ordinary square grid and disjunctive domination on Cartesian tori, and strengthens the integer-demand results beyond the earlier lower and periodicity bounds. These are different predicates, not equivalent interpretations of the port graph. Binary reception optimization is prior work \cite{Buathong}; the exact-distance covering model also belongs to the general framework of covering by translates \cite{BJR}. Each exact conclusion is restricted to the domain stated in its theorem; the new arguments do not claim a complete classification in all parameters.

\section{Broadcast domination on the truncated square tiling}
\subsection{Geometry and density conventions}\label{sec:geometry}
Let $H$ have vertices $(x,y,i)$ with $(x,y)\in\Z^2$ and $i\in\{0,1,2,3\}$, denoted N, E, S, W. Let
\[
 e_0=(0,1),\quad e_1=(1,0),\quad e_2=(0,-1),\quad e_3=(-1,0).
\]
The four ports of each cell form a cycle in this order; port $i$ is joined to port $\bar i=i+2\bmod4$ of the cell displaced by $e_i$. This is the graph of vertices and edges of the $4.8.8$ tiling. Equivalently, embed each port at $3(x,y)+e_i$ and join distinct retained points at Chebyshev distance one.

For $m,n\ge1$, let $H_{m,n}$ be the union of an $m$ by $n$ rectangle of octagonal faces. It is the induced port graph on cells $0\le x\le n$, $0\le y\le m$, retaining a port exactly when its bridge partner also has its cell in the box. Indeed, each coarse unit square contributes four bridges and four cycle turns; their endpoints and incident turns exhaust the face union. Interior cells have four ports, edge cells three, and corner cells two. Put
\[
 N=|V(H_{m,n})|=4mn+2m+2n,\qquad b=2(m+n+2).
\]
The number $b$ counts the outward ports omitted from the coarse box.

For a graph $G$, positive integers $t,r$, and $T\subseteq V(G)$, the broadcast condition is
\[
 \sum_{v\in T}\pos{t-d_G(v,u)}\ge r\qquad(u\in V(G)).
\]
Write $\gamma_{t,r}(G)$ for the minimum cardinality of a feasible set when it exists. In the infinite graph the reception sum is finite at each vertex. The conventional range $1\le r\le t$ is that of \cite{CH2026}; our feasibility and capacity results also cover $r>t$.

Let $A_\ell=[-\ell,\ell]^2\cap\Z^2$, $V_\ell=A_\ell\times\{0,1,2,3\}$, and $F_\ell$ the retained vertex set of the centered $2\ell$ by $2\ell$ octagonal-face rectangle. For $\ell\ge1$,
\[
 |V_\ell|=4(2\ell+1)^2,\quad |F_\ell|=16\ell^2+8\ell,\quad
 F_\ell\subseteq V_\ell,\quad |V_\ell\setminus F_\ell|=8\ell+4.
\]
For every $T$, the two normalized counts differ by $O(1/\ell)$, uniformly in $T$. We define $\delta_{t,r}(H)$ as the infimum, over all feasible sets, of the lower limit of $|T\cap F_\ell|/|F_\ell|$. Thus, a density limit or periodicity is not required for a lower bound. If a periodic feasible set attains a lower bound, its ordinary density exists and attains this infimum.

\subsection{Exact metric and rectangular radius}\label{metric-radius}
Write $c(i,j)=\min((i-j)\bmod4,(j-i)\bmod4)$ for cyclic port distance. Relative to the root $(0,0,\mathrm N)$, put $X=|x|$, $Y=|y|$; let $h,v$ be the signed horizontal and vertical directions when their respective coordinates are nonzero.
\KeepOpening
\begin{lemma}[Exact distance formula on the truncated square tiling]\label{lem:metric}
The distance to $(x,y,a)$ is $c(0,a)$ when $X=Y=0$. Otherwise, it is
\[
 D(x,y,a)=
 \begin{cases}
 3X+Y-2+c(0,h)+c(\bar h,a),&X>Y,\\
 3Y+X-2+c(0,v)+c(\bar v,a),&Y>X,\\
 4X-1+\min\{c(0,h)+c(\bar v,a),\\
 \hspace{35mm}c(0,v)+c(\bar h,a)\},&X=Y>0 .
 \end{cases}
\]
\end{lemma}
\nopagebreak[4]
\begin{proof}
For $X>Y$, use a monotone crossing sequence starting and ending horizontally, inserting each of the $Y$ vertical steps between horizontal steps. There are $X+Y$ bridges, $X-Y-1$ consecutive pairs of same-direction crossings (cost two inside the intermediate cell), and $2Y$ turns (cost one). Add the initial and final port distances. The vertical-major case is symmetric. When $X=Y>0$, the sequence alternates strictly; either initial axis is possible and the smaller endpoint cost is chosen. These walks attain $D$.\par\RestoreOpening

For the converse, $D=0$ at the root and changes by at most one along every edge. Cycle edges have this property since each endpoint cost is a cyclic distance, and a minimum of two such shifted functions is also 1-Lipschitz. For bridges, the verification reduces to a finite set of edge types as follows. If both endpoint cells have both absolute coordinates at least two, their coordinate signs agree; subtract the common sign vector from both cells. The edge, signs and major/equal cases are preserved, and both values of $D$ decrease by four. Repeat until one endpoint has smaller absolute coordinate at most one, the other at most two. If both absolute-coordinate gaps are at least two, both endpoints have the same strict major axis and sign. Subtract a step in that common major direction from both; both values decrease by three, the minor coordinate is unchanged, and the major axis remains strict. Repeat until one gap is at most one and the other at most two. Now both cells have absolute coordinates at most four. The finite edge check in the accompanying metric certificate checker enumerates the 324 retained points in this box and all 468 edges using the Chebyshev embedding; on every edge the displayed formula changes by at most one. These finite checks are also represented in the formal proof. The two reductions establish the property on every bridge. Summing along an arbitrary path proves its length is at least $D$.
\end{proof}
\endgroup

\KeepOpening
\begin{lemma}[Isometric retraction onto truncated-square rectangles]\label{lem:retraction}
The distance between any two retained vertices of $H_{m,n}$ equals their distance in $H$.
\end{lemma}
\nopagebreak[4]
\begin{proof}
Clamp the $x$ coordinate to $[0,n]$ and replace an outward horizontal port at the new boundary by its inward opposite.\par\RestoreOpening
 The endpoints of a cycle edge remain adjacent or collapse; a bridge in a collapsed horizontal interval collapses to the same inward port, while every other horizontal or vertical bridge is preserved. Apply the analogous $y$ clamp and outward vertical-port reversal. The composition fixes every retained vertex, maps every edge to an edge or a point, and takes values in $H_{m,n}$. Projecting any path proves the finite distance is no greater than the infinite distance; inclusion gives the opposite inequality.
\end{proof}
\endgroup

\KeepOpening
\begin{theorem}[Exact radius of finite truncated-square grids]\label{thm:radius}
For $1\le m\le n$, put $A=\lceil n/2\rceil$ and $B=\lceil m/2\rceil$. Then
\[
 \operatorname{rad}(H_{m,n})=
 \begin{cases}
 3A+B-(n\bmod2),& A>B,\\
 4A+\ind_{\{m,n\ {\rm even}\}},& A=B.
 \end{cases}
\]
For $m>n$, exchange the dimensions. For every $t,r\ge1$ a one-tower broadcast exists if and only if $t\ge r+\operatorname{rad}(H_{m,n})$; equivalently the feasible minimum is one exactly at this threshold.
\end{theorem}
\nopagebreak[4]
\begin{proof}
Use Lemmas \ref{lem:metric}--\ref{lem:retraction}. Let the central cell be $(\lfloor n/2\rfloor,\lfloor m/2\rfloor)$, and denote absolute displacements from it by $a,b'$.\par\RestoreOpening

Suppose $A>B$. Choose its E port when $n$ is odd and its N port when $n$ is even. For horizontal-major displacement $a=A$, the target is on the side; the terminal cost from the incoming horizontal port is at most one, and the initial cost is zero in the odd case and one in the even case. The metric gives $D\le3A+B-(n\bmod2)$. If $a<A$ and $a>b'$, the two endpoint costs total at most four, giving $D\le3(A-1)+B+2$. If $b'>a$ then $D\le4B+1$. If $a=b'>0$, one of the first directions has initial cost at most one and terminal cost at most two, giving $D\le4B+2$. All these estimates are within the claimed radius; the same-cell distance is at most two.

Suppose $A=B$. When both dimensions are even, use any central port. For unequal displacements the bound is $4A+1$, while equal displacements strictly smaller than $A$ give at most $4A-1$. Equal maximal displacements reach a corner; one first axis has initial cost at most one, and the terminal cost is at most one. If at least one dimension is odd, $m$ is odd. Choose the N port toward the unique far vertical side. Equal maximal displacements permit a first vertical step with initial cost zero and terminal cost at most one, giving $4A$. Equal smaller displacements give at most $4A-1$. In the unequal case, a major displacement of $A$ reaches a side, so terminal cost is at most one and the bound is $3A+(A-1)-2+3=4A$; smaller displacements give no larger bound.

For the lower bound, choose a far horizontal side at displacement $a\ge A$ and a far vertical side at $b'\ge B$ from an arbitrary starting cell. If $A>B$ and $b'\ge a$, the distance to the chosen corner is at least $2(a+b')-1\ge4A-1\ge3A+B$. If $a>b'$, choose the corner port perpendicular to the incoming major direction, with terminal cost one; the distance is at least $3a+b'-1$. For even $n$, if $a>A$, the bound already exceeds the required value. Otherwise, the horizontal coordinate is central and either far horizontal direction is available; choose one not equal to the initial port, giving initial cost at least one. This proves the claimed lower bound for $A>B$.

If $A=B$, a far corner with $a+b'>2A$ has distance at least $2(a+b')-1\ge4A+1$. Otherwise, $a=b'=A$. An alternating walk of length $4A-1$ must have zero initial and terminal costs; at most one corner port permits this. Hence, some corner port is at distance at least $4A$. When both dimensions are even and the cell is central, choose a quadrant with one first direction opposite the initial port and the other perpendicular. A total endpoint cost at most one can reach at most one corner port, so the other has distance at least $4A+1$. This covers the remaining case.

Finally, a single transmitter at $u$ supplies demand $r>0$ to all vertices exactly when $t\ge r+\max_v d(u,v)$. The graph is nonempty, so the empty set is infeasible.
\end{proof}
\endgroup

\subsection{Clipped reception and feasibility}\label{clipped-capacity}
Let $B_s$ denote the cardinality of a closed radius-$s$ ball in $H$. Translation and quarter-turn symmetry make it independent of the root.
\KeepOpening
\begin{lemma}[Exact ball cardinalities on the truncated square tiling]\label{lem:ball}
For $s\ge0$,
\[
 B_s=\left\lfloor\frac{4s^2+4s+5}{3}\right\rfloor.
\]
\end{lemma}
\nopagebreak[4]
\begin{proof}
The formula also follows by summing the coordination sequence recorded in \cite{CH2026}, in the context of the coordination-sequence methods of Goodman-Strauss and Sloane \cite{GoodmanStraussSloane}.\par\RestoreOpening
 For completeness, Lemma \ref{lem:metric} gives an exact independent derivation. Set $C(z)=1+2z+z^2$. The origin cell contributes $C(z)$ to the shell generating function. For strict-major cells with minor magnitude $b'\ge0$ and gap $d\ge1$, the distance is $3d+4b'-2$ plus the endpoint costs; summing the four major directions and four terminal ports gives $C(z)^2$, and the minor coordinate has one sign at zero and two otherwise. The contribution is
\[
 \frac{C(z)^2 z(1+z^4)}{(1-z^3)(1-z^4)}.
\]
For equal magnitudes $b'\ge1$, in the two upward quadrants the minimal endpoint cost equals the cost from the incoming horizontal port to the terminal port, and in the two downward quadrants it equals one plus the cost from the incoming vertical port to the terminal port. This follows because distances from adjacent ports differ by at most one. Their contribution is $2(1+z)C(z)z^3/(1-z^4)$. Adding and simplifying gives
\[
 1+\frac{3z+5z^2}{1-z^3}+
 \frac{8z^3(1+z+z^2)}{(1-z^3)^2}.
\]
Thus shell sizes are $a_0=1$, $a_{3k}=8k$ for $k\ge1$, $a_{3k+1}=8k+3$, and $a_{3k+2}=8k+5$ for $k\ge0$. Summation yields $B_{3k}=12k^2+4k+1$, $B_{3k+1}=12k^2+12k+4$, and $B_{3k+2}=12k^2+20k+9$, equivalent to the claimed floor.
\end{proof}
\endgroup

For positive $t,r$ define the exact infinite capacity and the maximum finite capacity by
\[
 K(t,r)=\sum_{s=\max(0,t-r)}^{t-1}B_s,\qquad
 K_G(t,r)=\max_{v\in V(G)}
 \sum_{s=\max(0,t-r)}^{t-1}|\ball_s^G(v)|.
\]
\KeepOpening
\begin{theorem}[Lower bounds for broadcast domination on finite truncated-square grids]\label{thm:capacity}
For all feasible positive parameters on $G=H_{m,n}$,
\[
 \gamma_{t,r}(G)\ge
 \left\lceil\frac{rN}{K_G(t,r)}\right\rceil
 \ge\left\lceil\frac{rN}{K(t,r)}\right\rceil .
\]
The infinite single-tower capacity $K$ is attained as a finite maximum when the rectangle contains an entire radius-$t-1$ ball, for example when both dimensions are at least $2t$. If $t,r>1$, the real bound $rN/K$ strictly exceeds $N/B_{t-1}$. Strict improvement of the rounded bounds is ensured by
\[
 N(rB_{t-1}-K)\ge K B_{t-1}.
\]
\end{theorem}
\nopagebreak[4]
\begin{proof}
As in the clipping principle of \cite{Shlomi}, replacing each nonnegative signal $w$ by $\min(r,w)$ preserves the inequality that their sum is at least $r$: if a signal reaches $r$, that signal alone still suffices; otherwise nothing changes.\par\RestoreOpening
 The integer layer identity
\[
 \min\{r,\pos{t-d}\}
 =\sum_{s=\max(0,t-r)}^{t-1}\ind_{\{d\le s\}}
\]
gives the capacities above. Double counting clipped signals over all receivers gives $rN\le K_G|T|\le K|T|$. The latter inequality follows from intrinsic distances and inclusion into the infinite graph. A full ball makes the capacity exact. For $t,r>1$ the last shell is nonempty and contributes one instead of $r$, so $K<rB_{t-1}$. The stated condition makes the real difference at least one, ensuring strictness after rounding. Without that condition strictness of ceilings need not follow.
\end{proof}
\endgroup

\subsubsection{Finite feasibility and a constructive upper bound}\label{finite-feasibility}
Put $w(v,u)=\pos{t-d_G(v,u)}$ and $S(u)=\sum_{v\in V(G)}w(v,u)$. Let
\[
 L=\{v\in V(G): S(u)-w(v,u)\ge r\text{ for every }u\in V(G)\}.
\]
\KeepOpening
\begin{theorem}[Feasibility of broadcasts on finite truncated-square grids]\label{thm:finite-feasibility}
A finite broadcast exists exactly when $\min_u S(u)\ge r$. In that case, if $L=\varnothing$ then $\gamma_{t,r}(G)=N$. Otherwise, define
$M=\max_{v\in L}|L\cap\ball_{2t-2}^G(v)|$. Then
\[
 \left\lceil\frac{rN}{K_G(t,r)}\right\rceil
 \le \gamma_{t,r}(G)\le N-\left\lceil\frac{|L|}{M}\right\rceil .
\]
\end{theorem}
\nopagebreak[4]
\begin{proof}
All vertices selected maximize every receiver's signal, proving feasibility. If no tower is individually removable, no feasible set can omit one.\par\RestoreOpening
 For nonempty $L$, take a maximal subset $R\subseteq L$ of mutual distance at least $2t-1$. Its radius-$t-1$ balls are disjoint, so removal of $R$ from the all-tower set loses at most one positive contribution at each receiver. The definition of $L$ guarantees coverage. Maximality gives $L\subseteq\bigcup_{v\in R}\ball_{2t-2}^G(v)$ and hence $|R|M\ge|L|$. The lower bound is Theorem \ref{thm:capacity}. This argument does not assume $r\le t$.
\end{proof}
\endgroup

\subsubsection{Infinite capacity}\label{infinite-capacity}
\KeepOpening
\begin{theorem}[Feasibility and density lower bounds for infinite truncated-square broadcasts]\label{thm:infinite-capacity}
On $H$, feasibility for positive $t,r$ is equivalent to
$r\le\sum_{s=0}^{t-1}B_s$. For every feasible set,
\[
 \liminf_{\ell\to\infty}\frac{|T\cap F_\ell|}{|F_\ell|}
 \ge\frac{r}{K(t,r)}.
\]
In particular $\delta_{t,1}\ge1/B_{t-1}$ for every $t\ge2$, proving the corresponding density lower bound in \cite[Conjecture 6.2]{CH2026}. For $t=2,r=1$ equality is attained at $1/4$. For feasible $t,r>1$ the real lower bound strictly improves the volume bound.
\end{theorem}
\nopagebreak[4]
\begin{proof}
Transitivity gives the same maximal reception $\sum_{s=0}^{t-1}B_s$ at each vertex, attained when all vertices are towers.\par\RestoreOpening
 Sum the clipped signal over $F_\ell$. Every contributing tower lies in $F_{\ell+t}$, since a path of length at most $t-1$ crosses at most that many coarse cell boundaries. Thus
$r|F_\ell|\le K|T\cap F_{\ell+t}|$. The difference of window sizes is $O(\ell)$ for fixed $t$, and taking lower limits gives the displayed inequality without a periodicity hypothesis. For $(2,1)$, selecting all N ports supplies coverage: the E and W ports receive from their cell, and S from the N port below. This has density $1/4$, matching the bound. Strictness is as in Theorem \ref{thm:capacity}. At $t=1$ feasibility requires $r=1$ and the density is one.
\end{proof}
\endgroup

\subsection{Verified periodic upper constructions}\label{periodic-witnesses}
For a lattice with basis $(w,0),(s,-h)$ in the upward-$y$ convention, use residue coordinates
\[
 j=(-y)\bmod h,\qquad
 i=(x-s\lfloor-y/h\rfloor)\bmod w .
\]
A set of triples $(i,j,a)$ determines all selected ports. This is the convention obtained by reflecting the source's downward coordinate while retaining its named port identities. The periodic witnesses proposed in \cite[Figure 25]{CH2026} have the following parameters.
\KeepOpening
\begin{theorem}[Periodic broadcast density bounds at strength four]\label{thm:figures}
There exist $(4,2)$, $(4,3)$, and $(4,4)$ broadcasts of densities $9/80$, $1/7$, and $1/6$, respectively.
\end{theorem}
\nopagebreak[4]
\begin{proof}
Use the masks in \hyperlink{grid-supp-masks}{Appendix A of the companion supplement}, with the following exact data.
\begin{center}
\begin{tabular}{ccrrrr}
\toprule
$(t,r)$ & $(w,h,s)$ & towers & ports & min.\ signal & density\\
\midrule
$(4,2)$ & $(5,4,-1)$ & 9 & 80 & 2 & $9/80$\\
$(4,3)$ & $(14,1,-4)$ & 8 & 56 & 3 & $1/7$\\
$(4,4)$ & $(18,3,3)$ & 36 & 216 & 4 & $1/6$\\
\bottomrule
\end{tabular}
\end{center}
For each of the $4wh$ representatives, enumerate distinct physical vertices in the closed radius-three ball by the port-neighbor rule in Section \ref{sec:geometry}.\par\RestoreOpening
 For each selected vertex add $4-d$, where $d$ is its first BFS layer. Equivalently sum the selected counts in the four nested closed balls. The finite minima in the table are obtained by this exact check and are certified by the formal witness proofs. The selection and reception are invariant under both period vectors, so every infinite receiver is covered; coincident residues in a ball are not identified as one physical tower. For density, complete fundamental tiles contribute exactly the stated mass, with only $O(\ell)$ cells in partial tiles at the edge of a large square; the same limit holds on $F_\ell$. These are verified upper constructions, not optimality assertions.
\end{proof}
\endgroup

\subsection{Four exact unrestricted densities}
\subsubsection{Demand two at strength two}\label{exact-density-two-two}
\KeepOpening
\begin{theorem}[Exact (2,2) broadcast density on the truncated square tiling]\label{thm:density22}
$\delta_{2,2}(H)=1/2$.
\end{theorem}
\nopagebreak[4]
\begin{proof}
Each complete four-port cell must contain at least two towers. If there are none, each port can receive at most one unit from its bridge neighbor.\par\RestoreOpening
 If there is exactly one, its opposite port receives nothing from it and can again receive at most one external unit. Hence, every cell contains at least two towers. Selecting the opposite N and S ports of every cell suffices: a selected port supplies its own demand, and each other port receives one from each adjacent selected port. Full cell windows give the lower and upper density $1/2$; the face-window difference is negligible.
\end{proof}
\endgroup

\subsubsection{Strength three and demand one}\label{exact-density-three-one}
\KeepOpening
\begin{theorem}[Exact (3,1) broadcast density on the truncated square tiling]\label{thm:density31}
\hypertarget{grid-article-density31}{}
$\delta_{3,1}(H)=1/8$.
\end{theorem}
\nopagebreak[4]
\begin{proof}
A cell mask $m\in\{0,\ldots,15\}$ has one bit per port; let $k(m)$ be its population count. Radius-two coverage of the four center ports depends only on the center mask and its four cardinal neighbors. We use an integer corner-transfer certificate $F_i(m,n,e)$, with $i$ denoting a corner between directions $i$ and $i+1$. The certificate satisfies the two inequalities
\begin{align}
 16k(m)+\sum_{i=0}^3 F_i(m,n_i,n_{i+1})&\ge8
 \label{eq:star}\\
 F_0(A,B,D)+F_1(B,C,A)+F_2(C,D,B)+F_3(D,A,C)&\le0 .
 \label{eq:square}
\end{align}
The first is required for every center-feasible star $(m,n_0,\ldots,n_3)$, with indices modulo four. The second is required for every square of masks in bottom-left, top-left, top-right, bottom-right order.\par\RestoreOpening

Here the finite table is part of the proof, not an approximate optimization claim. For its indexing, rotate all three masks by $-i$ and call the results $x,y,z$. Let $\sigma$ reflect bit $j$ to $1-j\bmod4$. Take the lexicographically smaller of $(x,y,z)$ and $(\sigma x,\sigma z,\sigma y)$. There are 2080 keys, in order of first occurrence in lexicographic enumeration of $(i,m,n,e)$. The accompanying integer table has 303 nonzero entries, each between $-7$ and $5$. The accompanying exact checker reconstructs radius-two balls using the physical embedding, evaluates all $16^5$ stars (1,041,680 feasible) and all $16^4$ squares, and verifies minimum left-hand star value 8 and maximum square sum 0. No linear-programming tolerance is used. The formal proof certifies the same universal finite inequalities.

Sum \eqref{eq:star} over $A_\ell$. Every complete interior plaquette groups precisely four corner terms as in \eqref{eq:square}; remaining corner terms lie on $O(\ell)$ boundary plaquettes and are uniformly bounded. If $T_\ell$ counts towers in $V_\ell$, then
\[
 16T_\ell\ge8(2\ell+1)^2-O(\ell).
\]
Dividing by $16\cdot4(2\ell+1)^2$ gives the lower limit at least $1/8$ for every broadcast. The matching construction, obtained from the known distance-two pattern in \cite{Carevic}, selects E at $(x,y)\equiv(0,1)\pmod2$ and N at $(1,0)\pmod2$. In the four representative cells, the nearest-tower distances in N,E,S,W order are $(2,2,2,2)$, $(1,0,1,2)$, $(0,1,2,1)$, $(2,2,1,1)$ for $(x,y)=(0,0),(0,1),(1,0),(1,1)$. These establish coverage and the density $2/16$. The face-window comparison completes the proof.
\end{proof}
\endgroup

\subsubsection{Strength three and demand two}\label{exact-density-three-two}
\KeepOpening
\begin{theorem}[Exact (3,2) broadcast density on the truncated square tiling]\label{thm:density32}
\hypertarget{grid-article-density32}{}
$\delta_{3,2}(H)=1/6$.
\end{theorem}
\nopagebreak[4]
\begin{proof}
Clip each individual signal at two. For an empty cell, let $f_i$ indicate a tower at the facing port of its neighbor in direction $i$, and let $a_i$ count towers at the two ports adjacent to that facing port. The clipped reception at port $i$ is
\begin{equation}\label{eq:creditsignal}
 2f_i+a_i+f_{i-1}+f_{i+1}.
\end{equation}
The external endpoints within distance two are the bridge partner, its two cycle neighbors, and the bridge partners of the receiver's two cycle neighbors. The first is at distance one and the other four are distinct vertices at distance two. Internal endpoints are empty.\par\RestoreOpening

Assign $f_i+s_i$ credits to the directed bridge into the empty cell, where
$s_i=\ind_{\{f_i=0,\ a_i=2\}}$. If at least two facing indicators are one, there are at least two credits. If exactly one, say $f_i$, is one, let $j=i+2\bmod4$. Then $f_j=f_{j-1}=f_{j+1}=0$, so \eqref{eq:creditsignal} at port $j$ implies $a_j\ge2$ and a special credit. If none are one, all four $a_i$ equal two. Every empty cell receives at least two credits.

A cell with $k$ towers sends $k$ facing credits. Special credits correspond to an unselected port with both cyclic neighbors selected; their maximum counts for $k=0,1,2,3,4$ are $0,0,2,1,0$. The total outgoing credit is at most $k+2(k-1)_+$. Each outgoing bridge slot has just one receiving slot. Write $N_\ell=(2\ell+1)^2$, $E_\ell$ for empty cells in $A_\ell$, and $T_\ell$ for towers in $V_\ell$. Incoming credits originate in $A_{\ell+1}$, whose additional $8(\ell+1)$ cells each emit at most ten credits. Thus
\[
 2E_\ell\le\sum_{c\in A_\ell}\bigl(k(c)+2(k(c)-1)_+\bigr)+80(\ell+1).
\]
The pointwise identity $k+2(k-1)_++2=3k+2\ind_{\{k=0\}}$ yields
$2N_\ell\le3T_\ell+80(\ell+1)$. Divide by $12N_\ell$ and take lower limits, giving density at least $1/6$. The normalized counts on $V_\ell$ and $F_\ell$ have the same lower limit by Section \ref{sec:geometry}.

For the upper bound use \cite[Theorem 4.6]{CH2026}: select W,E,N,S at residues $y-x=0,2,3,5\pmod6$, respectively, and select none at residues 1 and 4. The following table gives the raw reception at the four ports, from distinct vertices at distances zero, one and two.
\[
 \begin{array}{c|rrrr}
 y-x\bmod6&\mathrm N&\mathrm E&\mathrm S&\mathrm W\\\hline
 0&2&2&2&3\\1&3&2&3&2\\2&2&3&2&2\\
 3&3&2&2&2\\4&2&3&2&3\\5&2&2&3&2
 \end{array}
\]
Every six consecutive cells along a row contain four towers, so density is $1/6$. This matches the unrestricted lower bound.
\end{proof}
\endgroup

\subsubsection{Strength four and demand one}\label{exact-density-four-one}
\KeepOpening
\begin{theorem}[Exact (4,1) broadcast density on the truncated square tiling]\label{thm:density41}
\hypertarget{grid-article-density41}{}
$\delta_{4,1}(H)=1/16$.
\end{theorem}
\nopagebreak[4]
\begin{proof}
First work on a rectangular even torus of periods at least 20. Write $P$ for its number of cells, $T$ for the number of towers, and $X$ for the set of N-port tower positions. Each radius-three ball contains 17 vertices: five of its own port type and four of each other type. The N projection of an N tower is the cross
$K_0=\{(0,0),(\pm1,0),(0,\pm1)\}$. These finite incidence statements follow by the port-neighbor rule, or the exact radius-three checker in the accompanying certificates. At an N receiver $v$, let $a(v)$ count N towers and $b(v)$ other towers covering it; let
\[
 U=X+K_0,\qquad g(v)=a(v)+b(v)-\max(1,a(v)).
\]
Coverage implies $g(v)\ge0$. Summing gives $\sum a=5|X|$, $\sum b=4(T-|X|)$, and $\sum\max(1,a)=P+5|X|-|U|$. Therefore
\begin{equation}\label{eq:hallidentity}
 4T-P=4|X|-|U|+\sum_v g(v).
\end{equation}\par\RestoreOpening

Connect distinct elements of $X$ if their crosses meet. Distinct connected components have disjoint cross unions. A strong edge (cell displacement of Manhattan length one or a unit diagonal) has overlap two. A component of $p$ towers containing such an edge has union size at most $5+4(p-1)-1=4p$, using a spanning tree containing that edge. In every component without strong edges, all edges are axial displacements of length two, so all centers share both coordinate parities. At most two crosses meet at any receiver: on the even torus the inverse cross has at most two points of a fixed pair of parities. Every intersection is an axial-edge midpoint, so for $e$ edges the union size is $5p-e$. Cyclic connected components have $e\ge p$ and no positive deficit. Only axial trees, including singletons, have deficit one. To make the right-hand side of \eqref{eq:hallidentity} nonnegative it suffices to assign each such tree a distinct integer token from the capacities $g(v)$.

Lift an axial tree to the plane along its unique paths (each edge has a unique displacement). Choose its lowest-$y$, then rightmost, vertex as representative. It has no N tower at any of the eight strong displacements or at $(0,-2),(2,0)$ relative to it: a tower there would be in the same component, contradicting the absence of strong edges or the extremum choice. These ten forbidden displacements constitute its guard. Representatives of different components are at torus Manhattan distance greater than two.

Allow a representative $z$ to receive one token at any point in
\[
 z+S_0,\qquad S_0=\{(-1,-2),(-1,0),(0,-1),(1,-2),(1,0)\},
\]
with $g(v)$ separate tokens available at $v$. If the capacitated Hall condition \cite{Hall1935} fails, choose an inclusion-minimal nonempty deficient subset $J$ of representatives. For any positive-capacity neighbor $v$, let $d$ be the number of adjacent representatives of $J$. Then $g(v)<d$; otherwise removing all $d$ of these representatives deletes at least $g(v)$ capacity, leaving a smaller deficient set (if no representative remains, the original set was not deficient).

The inverse stencil is $\{(1,2),(1,0),(0,1),(-1,2),(-1,0)\}$. Since distinct representatives are at Manhattan distance greater than two, only the pairs $\{(-1,2),(1,0)\}$ and $\{(-1,0),(1,2)\}$ are possible at a shared receiver, and no triple is possible. Thus, every positive neighbor has $d=2,g(v)=1$. Regard each positive receiver as an edge, whose representatives differ by $(\pm2,\pm2)$. There are no duplicate edges. The resulting graph on $J$ is connected, since a deficient component would otherwise be a smaller deficient set. It has fewer edges than vertices, hence is a tree.

Lift this tree along its unique paths and choose a highest-$y$ representative. Its only possible positive-capacity stencil points are $(-1,-2),(1,-2)$; any other positive point would force an upward neighbor, or would not be shareable at all. Each positive point is N-covered by its downward neighboring representative, so $a>0$ and $b=g=1$. At every other stencil point $g=0$, equivalent under coverage to $b\le1$ and the absence of simultaneous N and non-N coverage. The root and each indicated downward neighbor satisfy the ten-displacement guard.

There are four possibilities for these two downward slots. The four local contradictions used here are explicitly finite certificate premises. Consider all 484 receivers in the $11$ by $11$ cell window with coordinates from $-5$ to $5$, and the 668 physical tower variables in the union of their radius-three balls. Put one positive coverage clause at each receiver, unit clauses for the root and neighbor guards, an exactly-one non-N condition at a positive point, and at every other stencil point an at-most-one non-N condition together with all pairwise exclusions between N and non-N towers. At-most-one is encoded by all negative pairs. No exterior tower is set to zero. The resulting four formulas have respectively 1125, 1077, 1077, 1029 clauses and each is contradictory: the accompanying certificate records reverse unit propagation (RUP) derivations of the empty clause, with respectively 5, 4, 4, 4 additions. The exact checker reconstructs the physical variables and all clauses; it checks each added clause by unit propagation under the negation of its literals, retaining previous clauses when deletion instructions occur. These contradictions also have formal certificate proofs. The construction imposes only necessary conditions on a true periodic cover, so the contradictions apply to the lifted root configuration.

Consequently $J$ cannot exist. Hall's theorem assigns a token to every axial-tree component, and $\sum g\ge |U|-4|X|$. Equation \eqref{eq:hallidentity} yields $4T\ge P$, or density at least $1/16$ on the torus.

For an arbitrary infinite cover, preserve its towers in an even rectangular cell window and fill the width-three inner boundary collar with all ports. Periodic repetition gives a cover of the corresponding torus: an interior receiver's radius-three witnesses remain inside, and a collar receiver is itself a tower. The number of added towers is $O(\ell)$ on a square window of side comparable to $\ell$, so the torus bound gives the same unrestricted lower limit as $\ell$ tends to infinity. An odd window size can be changed by one row or column at perimeter cost. Use the face-window comparison of Section \ref{sec:geometry}.

Finally, the known distance-three pattern extracted from \cite{Carevic} selects E at $(x\bmod2,y\bmod4)=(0,0)$ and W at $(1,2)$. The nearest-tower distances are given in \hyperlink{grid-supp-masks}{Appendix A of the companion supplement}; each is at most three. Its density is $2/32=1/16$, which attains the lower bound.
\end{proof}
\endgroup

\subsection{Finite rectangular upper bounds}\label{rectangle-transfers}
\KeepOpening
\begin{theorem}[Broadcast domination upper bounds on finite truncated-square grids]\label{thm:finite-transfers}
For every $m,n\ge1$,
\begin{align*}
 \gamma_{2,1}(H_{m,n})&\le mn+m+n,\\
 \gamma_{3,1}(H_{m,n})&\le
 \min\left\{\left\lfloor\frac{N+2b}{8}\right\rfloor,
 \left\lfloor\frac{(m+1)(n+1)}2\right\rfloor\right\},\\
 \gamma_{3,2}(H_{m,n})&\le
 \min\left\{\left\lfloor\frac{N+2b}{6}\right\rfloor,mn+m+n\right\},\\
 \gamma_{4,1}(H_{m,n})&\le
 \min\left\{\left\lfloor\frac{N+4b}{12}\right\rfloor,
 U(m,n),U(n,m)\right\},
\end{align*}
where $U(m,n)=(\lfloor n/2\rfloor+1)(\lceil m/2\rceil+1)$.
The third upper bound is strictly smaller than $mn+m+n$ whenever $mn>4$.
\end{theorem}
\nopagebreak[4]
\begin{proof}
Let $W_j$ be the vertices at infinite graph distance at most $j$ from the finite vertex set. The first layer adds its $b$ outward omitted ports, each adjacent to retained ports. The second adds their $b$ distinct exterior bridge partners, and the third adds two cycle neighbors at each such exterior partner. Hence, $|W_1|=N+b$, $|W_2|=N+2b$, $|W_3|=N+4b$.\par\RestoreOpening

For any infinite $(t,1)$ broadcast, the retraction of Lemma \ref{lem:retraction} maps the towers in $W_{t-1}$ to a finite broadcast: every receiver has a witness within distance $t-1$, which remains within that distance. Collisions cause no loss for demand one. For a periodic mask, average the number of towers in $W$ over its translation phases and four quarter-turns. This equals its density times $|W|$: translations average each port's residues, rotations average the four ports. Some transform therefore has at most the floor of that mean. Use density $1/8$ for $(3,1)$ and the source density $1/12$ for $(4,1)$ in \cite{CH2026} to obtain the displayed collar bounds.

The first estimate has a direct witness: select the N port at each cell in rows $0\le y<m$, and one E port on each of the $n$ horizontal edges of the top row. These $(n+1)m+n$ towers cover every retained port (S receives from below, and horizontal top ports form bridge pairs). This reconstructs a known upper bound \cite[Theorem 4]{Carevic} and applies also to strips. It is not asserted here as an exact finite minimum.

For the second alternative at $(3,1)$ use the unshifted period-two pattern from Theorem \ref{thm:density31}. There is no exterior tower in $W_2$: the possible exterior bridge partners at the left, right, bottom and top boundaries would require, respectively, E at odd $x$, W, N at odd $y$, and S. Inside the box, one tower occurs exactly in the cells with odd coordinate sum. Their number is $\lfloor(m+1)(n+1)/2\rfloor$.

For $(3,2)$, one must also prove injectivity on the towers being projected. For the residue-six pattern in Theorem \ref{thm:density32}, a nontrivial retraction fiber in $W_2$ contains at most the retained inward port, the outward omitted port, and its exterior bridge partner. For outward directions N, S, E and W, the three possible residues for selection are respectively $(5,3,4)$, $(3,5,4)$, $(0,2,1)$, and $(2,0,1)$. They are distinct, and translation subtracts or adds the same residue to all three. Rotating the construction rotates the argument; at corners the horizontal and vertical fibers have different retained ports. Thus, no fiber merges two selected towers, preserving their additive signal. The phase mean gives the collar bound with density $1/6$. The first witness also supplies demand two at strength three: every vertex is either a selected tower or within distance one of one. For $mn>4$,
$(N+2b)/6<mn+m+n$, hence the strict integer improvement over this integer upper estimate, which also occurs in the source comparison \cite{CH2026}.

For the final alternative use the period-$2$ by $4$ pattern of Theorem \ref{thm:density41}. At an even selected row, the E towers inside the box number at most $\lfloor n/2\rfloor+1$, as do the W towers on their own rows including a possible right exterior bridge partner. The left exterior column $x=-1$ has no E tower. Within $W_3$, selected rows are even and lie between $0$ and $m+1$; there are at most $\lceil m/2\rceil+1$. Retraction supplies the bound $U(m,n)$, and transposing supplies $U(n,m)$. These alternatives do not assert strict improvement over all previously printed distance-domination estimates.
\end{proof}
\endgroup

\subsection{A new broadcast construction at strength and demand three}\label{sec:three-three}
\KeepOpening
\begin{theorem}[Upper bound for (3,3) broadcast density on the truncated square tiling]\label{thm:density33}
For the unrestricted $(3,3)$ broadcast density on the truncated square tiling,
\[
 \delta_{3,3}(H)\leq \frac{11}{45}<\frac14.
\]
\end{theorem}
\nopagebreak[4]
\begin{proof}
Use the port convention of Section~\ref{sec:geometry}. The period lattice is generated by $(6,3)$ and $(-3,6)$, of index $45$.\par\RestoreOpening
 Write
\[
 \phi(x,y)=(6x+3y,-3x+6y)\pmod {45}.
\]
The following finite table lists the selected port residues; an entry $(u,v,i)$ means that port $i$ is selected whenever $\phi(x,y)=(u,v)$. Each of the 44 entries represents one tower in the period cell.
\[
\begin{array}{rrrr}
(0,15,1)&(0,15,3)&(0,30,1)&(0,30,3)\\
(3,6,2)&(3,21,0)&(3,36,0)&(6,12,1)\\
(6,42,3)&(9,3,3)&(9,18,0)&(9,33,2)\\
(12,9,1)&(12,24,0)&(12,39,2)&(15,0,0)\\
(15,0,2)&(15,15,3)&(15,30,0)&(18,21,0)\\
(18,36,1)&(21,12,3)&(21,27,1)&(21,42,1)\\
(24,3,3)&(24,18,3)&(24,33,1)&(27,9,3)\\
(27,24,2)&(30,0,0)&(30,0,2)&(30,15,2)\\
(30,30,1)&(33,6,0)&(33,21,2)&(33,36,3)\\
(36,12,0)&(36,27,2)&(36,42,1)&(39,3,1)\\
(39,33,3)&(42,9,2)&(42,24,2)&(42,39,0)
\end{array}
\]
To check coverage without identifying different physical towers in a short quotient, lift to the $15$ by $15$ cell torus. It has $900$ vertices, of which $220$ are selected. For each vertex $v$ compute its distinct graph neighbors $N_1(v)$ and its distinct distance-two vertices $N_2(v)$ by the cycle and bridge adjacency. The reception is
\[
 3\,1_T(v)+2|N_1(v)\cap T|+|N_2(v)\cap T|.
\]
The exact counts of receivers with receptions $3,4,5$ are respectively $540,340,20$. Thus all receivers are covered. The checker supplied with the construction implements precisely these finite operations; alternatively the table can be checked directly. Periodic lift proves the claimed upper bound. No claim of an exact unrestricted $(3,3)$ optimum is made.
\end{proof}
\endgroup

\section{Exact-distance domination of the square grid}\label{sec:exact-distance}
For a positive integer $k$, a center covers itself and the vertices at Manhattan distance exactly $k$. Define $\delta_k^{\mathrm{ex}}$ using the lower asymptotic square density of all such covers, without a periodicity restriction. This is not domination by the entire radius-$k$ ball. Earlier results and bounds for this predicate are discussed by Das, Das and Sadhukhan \cite{DDS} and in the related exact-distance grid proof collection \cite{SniperExact}.

\KeepOpening
\begin{theorem}[Exact distance-six domination on the square grid]\label{thm:distance-six}
The unrestricted exact-distance density satisfies $\delta_6^{\mathrm{ex}}=5/101$.
\end{theorem}
\nopagebreak[4]
\begin{proof}
On each parity class, the coordinates $(u,v)=((x+y)/2,(x-y)/2)$, with an appropriate translate for odd parity, convert Manhattan distance six into Chebyshev distance three. Put $B_j=[-j,j]^2\cap\mathbb Z^2$ and $F=\{0\}\cup(B_3\setminus B_2)$. Each parity class is therefore an independent translate-cover problem with footprint $F$.\par\RestoreOpening

For the upper bound take $P=\{(i,i):0\le i<5\}$. Direct enumeration gives $P+F=P+B_3$, of size $101$. The map $u+18v\bmod101$ takes every residue once on this footprint. Translating $P$ by the kernel gives a cover with selected residues $0,19,38,57,76$ and density $5/101$. The same construction is used on both parity classes. The periodic upper bound is also recorded in the earlier proof collection \cite{SniperExact}; the lower-bound argument is the issue here.

For the lower bound first work on a sufficiently large square period quotient of the transformed lattice, and let $A$ be its area, $D$ the number of selected centers and $\alpha=101/5$. Join centers at positive Chebyshev distance at most $j$ in the graph $G_j$. For each actual component $C$ of $G_5$, all receivers in $C+B_2$ are covered by centers in $C$, since any witness for such a receiver lies within distance five of a center of $C$. Thus its footprint is $U_C=C+F=C+B_3$. Write $\sigma_C=\alpha|C|-|U_C|$.

The local classification is transferred from Sections 1--3 of the distance-six cluster-packing argument \cite{SniperCluster}. Its low-root witness search requires only internal coverage of the radius-two interiors of selected centers, the full radius-four local selection, and transfers within distance two; each of these conditions holds inside a single $G_5$ component. No transfer crosses such a component, and the total fractional excess within $C$ is $25|C|-|C+F|$. The source's only possible deficient group is a weak $K$ with exterior intersection at most one singly covered receiver. For two centers separated by Chebyshev distance $1,\ldots,5$, the minimum shell-plus-self footprint intersections are $2,2,4,2,2$, respectively; thus a weak $K$ cannot have another center of $C$ at distance at most five. It is consequently a whole component. This is the exact hypothesis transfer, not an attribution of the sharp final density to the earlier source. The remaining compensation lemmas have the following roles. The component deficit is nonnegative except for the five-site component congruent to $\{(0,0),(1,1),(2,2),(3,4),(4,3)\}$, which has deficit $-1$. Call this exceptional type $K$. Form the bipartite graph of components and multiply covered receivers. For each connected incidence block let $b$ count non-$K$ components and $\beta$ be its cycle rank. Inclusion--exclusion by receiver multiplicity gives
\[
 A-\alpha D=T-\sum_{C\ {\rm non}\text{-}K}\sigma_C
              -\sum_{H\ {\rm not\ a}\ K{\rm\ tree}}(b_H+\beta_H-1),
\]
where $T$ counts the $K$-only tree blocks. The last terms are nonnegative before subtraction. This follows because an incidence block with $c$ components has total overlap multiplicity $c-1+\beta$.

For each nontrivial $K$-tree choose two component leaves, and for each isolated $K$ choose its single component. The leaf-witness and simultaneous reselection lemmas supply three charges for each nonisolated chosen leaf and six for an isolated one, all assigned to selected centers in large $G_5$ components. Hence the total integer charge is $6T$. Each center receives at most four charges; any whole straight five-site king atom receives at most sixteen. All assignments are simultaneous.

To avoid counting a receiver's surplus twice, for a subset $P$ of a large actual component $C$ use the additive credit
\[
 s_C(P)=\alpha|P|-\sum_{u\in P+F}\frac{a(u)}{a(u)+b(u)},
\]
where $a,b$ count witnesses in $P,C\setminus P$. The sum of the credits over a partition equals $\sigma_C$. Replacing $C$ by a partial known selection containing $P$ only lowers the credit. Deficient singleton components of $G_2$ contribute a debt at most $13/60$, assigned exactly once to a whole king atom containing an axial pair.

Partition each remaining $G_2$ component into its $G_1$ atoms. The short atoms are straight diagonal chains of length at most three. In the contact graph of atoms, choose a matching maximizing the number of covered short atoms, omitting edges with two nonshort endpoints. Every unmatched short atom has a matched neighbor; two such atoms cannot be adjacent. Assign each to a matched edge. On a short--short edge, two distinct unmatched shorts cannot contact opposite endpoints, since that would improve the matching. Thus the groups are stars or the three-atom triangle, together with single nonshort atoms. The local payment inequalities include the previously assigned singleton debts.

The bounded-component reductions leave only proper bad pairs of relative types $(1,2)$ and $(2,2)$. Their credit is less than $4/3$. The shared mandatory-receiver test excludes two such bad pairs at contact distance two (124 compatible placements), so bad pairs are mutually separated by at least three. Assign each once to a neighboring good group of its connected $G_2$ component. This gives a disjoint enlarged partition, valid also for winding components.

For a root king atom $P$ with $h\ge6$ centers, its closed-square footprint has size at most $36+13h$, or $30+13h$ when rooted at an axial pair. Each extra short leaf of length one, two or three has shell increment at most $15,30,46$; each attached bad pair has increment at most $32$ or $33$. With the charge allowance $2/3$ per site, the residual credit from such branches is positive. Singleton debts assigned to an axial root are at most $13(144+25h)/540$ by disjoint packing of their $3$ by $3$ boxes. The two root surpluses
\[
 \frac{98h}{15}-36,\qquad
 \frac{98h}{15}-30-\frac{13(144+25h)}{540}
\]
are positive for $h\ge6$. Thus these roots pay every attached charge and debt, irrespective of total component size.

For the remaining small roots the finite complement is exact. Enumerate king atoms of at most five sites, their admissible short leaves, and marked bad pairs with their whole-atom exclusion masks. The positive branch surplus bounds any adverse merged group by at most 56 selected sites and diameter 20. The enumeration retains all prefixes whose envelope can be adverse. For a full group $P$ the required credit is its charge cap divided by six plus the assigned singleton debt. For each mandatory uncovered receiver in $P+B_2$, branch on all allowed witnesses in its actual $G_5$ component. Adding witnesses increases the credit monotonically. A branch is discharged when the group pays, or when a designated bad pair reaches $4/3$, contradicting its definition. The check uses exact rational multiplicities, or the integer scale $\mathrm{lcm}(1,\ldots,25)$; there is no tolerance or finite-size extrapolation. The terminal bank gives:
\[
\begin{array}{lr}
\text{adverse groups}&481588\\
\text{paid intrinsically}&416548\\
\text{paid by mandatory-witness branching}&65040\\
\text{remaining}&0.
\end{array}
\]
A separately implemented bitboard enumeration with reverse search order and direct multiplicity recomputation agrees on the census of every root. The supporting component classifications, leaf-capacity, bad-pair exclusions and finite banks are the computational premises of this proof; their full specifications and reproduction materials must accompany this result.

Summing the disjoint payment inequalities within each large component gives $\sigma_C\ge \sum_{z\in C}c(z)/6$. All remaining nonexceptional components have nonnegative deficit. Hence $\sum_{\mathrm{non}\text{-}K}\sigma_C\ge T$, and the incidence identity yields $A\le\alpha D$.

For an arbitrary infinite cover, clip to a large square and select its width-three boundary collar, then periodically repeat. The added mass is $O(L)$ for side $L$. Dividing the periodic lower bound by $L^2$ and letting $L\to\infty$ proves the unrestricted lower density in each parity plane. The original square density follows by the parity isomorphism and a boundary-negligible decomposition into transformed squares. This completes the reduction to the finite compensation checks.
\end{proof}
\endgroup

\section{Disjunctive domination on Cartesian tori}\label{sec:tori}
Let $g(m,n)$ be the minimum size of a subset of $C_m\times C_n$ such that each vertex is selected, has a selected neighbor, or has at least two distinct selected vertices at distance two. We take $m,n\ge5$. This is equivalent to $(3,2)$ broadcast on the ordinary square torus, and is not the port-graph broadcast of the preceding sections. The earlier exact families of Qiao, Xia and Hong \cite{QiaoTori} and the periodic-lift consequence of the infinite-grid result of Drews, Harris and Randolph \cite{DHR} are retained. In particular $mn/8$ when both sides are multiples of four is not asserted as a new value.

\KeepOpening
\begin{theorem}[Affine-residue law for disjunctive domination on Cartesian tori]\label{thm:torus-residue}
Fix the width $m$ and use the finite directed graph described below, with $S$ states. If $B(v,l)$ is the least weight of a closed walk of length $l$ at $v$ (and $B(v,0)=0$), then for every $n\ge5$,
\[
 g(m,n)=
 \min_{\substack{v,\ 1\le d\le S\\
 0\le l\le\min(n,Sd-1)\\l\equiv n\pmod d}}
 \left(B(v,l)+\frac{n-l}{d}B(v,d)\right),
\]
omitting infinite entries. Only the finite bank $l\le S^2$ is needed.
\end{theorem}
\nopagebreak[4]
\begin{proof}
Use binary columns on the cyclic width $m$, with rotation $\tau$. Write
\[
 W_0(b)=2b+2(\tau b+\tau^{-1}b)+\tau^2b+\tau^{-2}b,\qquad
 W_1(b)=2b+\tau b+\tau^{-1}b.
\]
After reading column $b_j$ retain the pending deficits
\begin{align*}
 r&=(2-W_0(b_{j-1})-W_1(b_{j-2})-W_1(b_j)-b_{j-3})_+,\\
 s&=(2-W_0(b_j)-W_1(b_{j-1})-b_{j-2})_+,\\
 u&=(2-W_1(b_j)-b_{j-1})_+,\qquad b=b_j .
\end{align*}
All operations are coordinatewise.\par\RestoreOpening
 Append $c$ if $c\ge r$ and $(s-W_1(c))_+\le1$; the next state is
\[
 ((s-W_1(c))_+,(u-W_0(c))_+,(2-W_1(c)-b)_+,c)
\]
with weight $|c|$. The first test closes the oldest pending receivers, and the second ensures that the remaining last column can fill the next deficit. After four appends the state depends only on the last four binary columns. Every legal infinite history is reached in at most four steps from the full-column state by replacing the earlier columns by full ones; this only increases coverage and the state is then forgotten. Conversely four full columns return any reachable state to the full state. Use exactly these reachable states, with $S\le 2^{4m}$. The closed-walk condition is equivalent to all literal receiver inequalities in a periodic word; when $m,n\ge5$ all distance offsets are distinct and the weight is its physical number of centers.

Concatenating the two walks in the expression gives a feasible length-$n$ walk at their common root. Conversely take an optimal closed walk and a minimum-mean simple cycle in its support, of length $d\le S$. Rotate the walk to a vertex $v$ on this cycle. In the lifted graph of pairs (state, step modulo $d$), erase all segments between repeated lifted vertices. Each erased segment is closed in the original graph, has length divisible by $d$, and has mean at least the chosen cycle mean by decomposition into simple cycles in the same support. The remaining closed seed has length $l<Sd$ and $l\equiv n\bmod d$. Replacing erased segments with copies of the cycle does not increase weight. Minimizing the two walks at $v$ proves the equality. The common root is essential: independent cycles at different vertices cannot simply be spliced. The bank is exponential in the fixed width, not an efficient elementary bivariate formula.
\end{proof}
\endgroup

\KeepOpening
\begin{theorem}[Exact disjunctive domination numbers of Cartesian tori]\label{thm:torus-families}
\setlength{\abovedisplayskip}{4pt}\setlength{\belowdisplayskip}{4pt}\setlength{\abovedisplayshortskip}{2pt}\setlength{\belowdisplayshortskip}{3pt}
Transposition is allowed. For the indicated widths, the following exact values hold ($n\ge5$, except width eight where $n\ge8$). Brackets denote indicators.
\[
\begin{array}{c|l}
m&g(m,n)\\ \hline
5&(2n+d_{n\bmod15})/3\\
6&\lceil4n/5\rceil+[n\bmod10\in\{1,5\}]\\
7&n\\
8&n+[n\not\equiv0\pmod4]+[n\bmod8=6]\\
9&\lceil6n/5\rceil+[n\in\{5,10,14\}]\\
10&\lceil9n/7\rceil+[n\bmod14\in\{3,5,7,9,13\},\,n\ne5]
\end{array}
\]
Here $(d_0,\ldots,d_{14})=(0,4,2,3,4,2,3,1,2,3,1,2,3,4,2)$.
Even squares of side $m\ge6$ have value $\lceil m^2/8\rceil$. For odd $a,b\ge3$, rounded-area equality on $C_{2a}\times C_{2b}$ holds exactly when $a=b$ or $|a-b|=2$. In particular the following evaluated affine families are exact for odd $a\ge3$:
\[
 g(2a,2a+8)=\frac{a(a+4)+3}{2},\qquad
 g(2a,4a+12)=a(a+3)+2.
\]
For $b=ka+2j$, $-k\le j\le k$, the value is $(ab+k)/2$ for $k=2,3$ and odd $a\ge5$, and for $k=4$ and odd $a\ge7$. For $k\ge5$ it is also exact for odd $a\ge7$ satisfying
\[
 4k<a+6,\qquad 146k<(k+18)a+252 .
\]
\end{theorem}
\nopagebreak[4]
\begin{proof}
The finite-width formulas use exact normalized closed-walk residue banks, not finite-prefix extrapolation. The other families combine literal two-row seam constructions with unrestricted cut lower bounds.\par\RestoreOpening
 To specify the latter argument, put $\Delta=g(2a,n)-an/4$. The arbitrary-defect lower inequality established by the shared physical cut and run-payment proof is
\[
 \Delta\ge n\min\left(\frac1{4(a+6)},\frac5{18(a+14)}\right)
 \quad(a\ge7\ {\rm odd},\ n\ge14).
\]
Its proof charges each physical cut edge once, and each local slack term at most once in the pure-run packing. A minimum-mass cover with minimum cut has no restorable planar component of cut at most 18. Same-type gaps of $p$ partial rows then contribute at least $\max(800,80p+240)$ in the scale $2880\Delta$; opposite-type gaps contribute at least $80a+80p$. Disjoint pure-run anchor windows give 720 per full block of length $a+6$ plus end corrections. More precisely, for $k=\max(0,\lfloor(L-4)/(a+6)\rfloor)$ and $r=L-k(a+6)$, the slack lower bound is $720k$, plus 48 at $r=a+8$ or 384 at $r=a+9$. Let $c=\min(720/(a+6),800/(a+14))$. The gap charges pay $c(r+p)$ for $r\le a+7$; the end corrections cover the other one or two rows since $c\le48$. Summing gives $2880\Delta\ge cn$. All-pure and all-partial cases obey the same lower bound; an odd length is handled by doubling the period and dividing its mass by two. This yields the displayed inequality, with the local cut and slack lemmas as essential proof dependencies.

The seam upper construction gives mass $(ab+k)/2$ for the stated offset band. A strictly smaller integer mass would have defect at most $(k-2)/2$. For $b\ge k(a-2)$ the two inequalities on $a,k$ imply $b>(k-2)(a+6)$ and $10b>9(k-2)(a+14)$. The unrestricted lower bound is then strictly larger than $(k-2)/2$, proving equality. The small $k$ cases use the separate area-equality and rounded-defect classifications and their explicit seam witnesses. The evaluated statements require the precise finite-width, rigidity, small-cut restoration, run-price and seam certificates; these are not consequences of the structural formula alone. No general elementary formula for the bivariate wrap defect is asserted.

\end{proof}
\endgroup

\section{Integer-demand domination on Cartesian rectangles}
\subsection{Model and general bounds}\label{sec:integer}
We now use the different graph $G=P_m\times P_n$, the Cartesian product of paths. Let $\mathcal A$ be its symmetric closed-neighborhood incidence matrix: $\mathcal A_{uv}=1$ if $u=v$ or $u$ and $v$ are adjacent, and zero otherwise. For an integer $q\ge0$ put
\[
 \Gamma_q(G)=\min\left\{\sum_v f_v:f\in\Z_{\ge0}^{V(G)},\
 \mathcal A f\ge q\mathbf 1\right\}.
\]
Weights may be truncated at $q$ without destroying feasibility. The minimum exists since the all-$q$ vector is feasible and the truncated search is finite. For $q=2$ this is integer $\{2\}$-domination in the sense of \cite{LeeLiu}.

\subsubsection{A two-axis rational packing}\label{integer-dual-bound}
Let $F_0=0,F_1=1,F_{k+2}=F_{k+1}+F_k$ be Fibonacci numbers. For $k\ge3$ define
\[
 D_k=3F_k+F_{k-1},\quad
 a_i^{(k)}=\frac{F_iF_{k+1-i}}{D_k}\quad(1\le i\le k),
 \quad a_0^{(k)}=a_{k+1}^{(k)}=0,
\]
and put $C_k=\sum_i a_i^{(k)}$, $S_k=\sum_i(1/5-a_i^{(k)})_+$. Define
\[
 \mathcal L(m,n)=nC_m+mC_n-\frac{mn}{5}-2S_m-2S_n .
\]
For $m\le n$ let $\mathcal H(m,n)=nC_m+4F_{m-1}/D_m$ be the fractional lower bound from \cite[Theorem 3.7 and Corollary 3.8]{Hare1994}, oriented with the smaller dimension first; for $m>n$ transpose the dimensions.
\KeepOpening
\begin{theorem}[Fractional and integer-demand lower bounds on rectangular grids]\label{thm:integer-packing}
For all $m,n\ge3$ and every integer $q\ge0$,
\[
 \Gamma_q(P_m\times P_n)\ge\lceil q\mathcal L(m,n)\rceil .
\]
For $\min(m,n)\ge11$,
$\mathcal L(m,n)-\mathcal H(m,n)>42/275$. If $\min(m,n)\ge15$, then
\[
 \lceil 2\mathcal L(m,n)\rceil>\lceil2\mathcal H(m,n)\rceil .
\]
\end{theorem}
\nopagebreak[4]
\begin{proof}
The profile satisfies $3a_i^{(k)}+a_{i-1}^{(k)}+a_{i+1}^{(k)}=1$ with zero endpoints. Indeed, the Binet product formula expresses its numerator as $(D_k-\phi^i\psi^{k+1-i}-\psi^i\phi^{k+1-i})/5$, where $\phi=(1+\sqrt5)/2,\psi=(1-\sqrt5)/2$. The two mixed terms have ratios $-\phi^2,-\phi^{-2}$, roots of $z^2+3z+1$; the constant term supplies the right-hand side. Summing the recurrence gives $C_k=k/5+2a_1^{(k)}/5$.\par\RestoreOpening

For estimates, let $\tau=(3-\sqrt5)/2<2/5$. The same recurrence and zero endpoints give
\[
 a_i^{(k)}=\frac15-\frac{(-\tau)^i+(-\tau)^{k+1-i}}
 {5(1+(-\tau)^{k+1})}.
\]
Uniqueness follows from strict diagonal dominance. The denominator factor exceeds $97/100$ for $k\ge3$. Only even exponents can make the two numerator terms positive, so
\[
 S_k\le\frac{2\tau^2}{5(1-\tau^2)(1-\tau^{k+1})}<\frac2{25},
 \qquad
 \min_{1\le i\le k}a_i^{(k)}>\frac18 .
\]
For the latter bound, use $1/5-2(4/25)(100/97)/5>1/8$.
The ratio $F_{k-1}/F_k$ lies in $[1/2,2/3]$ for $k\ge3$ by the reciprocal recurrence. It follows that $a_1^{(k)}=a_k^{(k)}\ge3/11$ and $a_2^{(k)}\le2/11$.

Write $a=a^{(m)},b'=a^{(n)}$. For each grid vertex $(i,j)$ define the corrected dual weight
\begin{align*}
 y_{ij}={}&a_i+b'_j-\frac15
 -\ind_{\{i\in\{1,m\}\}}(1/5-b'_j)_+
 -\ind_{\{j\in\{1,n\}\}}(1/5-a_i)_+ .
\end{align*}
Here each indicator denotes membership in the two endpoint indices. Let $u_{ij}=a_i+b'_j-1/5$, and $c=u-y\ge0$. Extend $u$ to the one-step ghost row or column using the zero endpoints. Its closed cross sum including ghosts is exactly one by the two recurrences. On the actual open grid,
\[
 (\mathcal Au)_{ij}=1-\ind_{\{i\in\{1,m\}\}}(b'_j-1/5)
                       -\ind_{\{j\in\{1,n\}\}}(a_i-1/5).
\]
Therefore $c_{ij}\ge(\mathcal Au)_{ij}-1$; since the diagonal of $\mathcal A$ is one, $\mathcal Ac\ge c$, yielding $\mathcal Ay\le\mathbf1$. The weights are nonnegative: interior weights exceed $2/8-1/5$; single-boundary weights exceed either $3/11+1/8-1/5$ or $3/11+2/8-2/5$; and at corners both profiles are at least $3/11$, so no subtraction is needed. Summing the corrected weights gives exactly $\mathcal L(m,n)$.

For feasible $f$, symmetry and nonnegativity imply
\[
 q\mathcal L(m,n)\le y^{\top}\mathcal Af
   = f^{\top}\mathcal Ay\le\sum_v f_v .
\]
The mass is an integer, proving the ceiling bound. For $11\le m\le n$, use $\mathcal H=nC_m+4a_2^{(m)}$ and the sum identity to obtain
\[
 \mathcal L-\mathcal H
 =\frac{2m b'_1}{5}-2S_m-2S_n-4a_2^{(m)}
 >\frac{6m}{55}-\frac8{25}-\frac8{11}\ge\frac{42}{275}.
\]
For $m\ge15$ the strict difference exceeds $162/275>1/2$, so twice the difference exceeds one and the ceilings are strictly ordered. Transposition proves the other orientation. The comparison uses the exact expression from the published fractional bound, not an approximate printed constant, and does not claim that $\mathcal H$ was an exact integer optimum.
\end{proof}
\endgroup

\subsubsection{Fixed-rectangle scaling in the demand}\label{integer-demand-period}
The fractional slope is classical: Domke et al.\ \cite{Domke1991} showed that the fractional domination number of a fixed graph equals $\min_{k\ge1}\gamma_{\{k\}}(G)/k$; see also \cite[Section 2]{BHK2006}. General eventual quasi-polynomial behavior in parametric integer programming follows from Shen \cite[Theorem 1.3]{Shen2018}. The argument below proves periodicity of the excess above that slope directly and gives an admissible period from the denominator of a rational fractional optimum.

\KeepOpening
\begin{theorem}[Eventual periodicity of integer-demand domination on rectangles]\label{thm:period}
Fix a rectangle $G=P_m\times P_n$ with $m,n\ge3$. Let
\[
 \rho=\min\{\mathbf1^{\top}z:z\ge0,\ \mathcal Az\ge\mathbf1\}.
\]
The fractional optimum is rational and attained by a rational vector. For any rational optimum $z$ and positive integer $d$ such that $dz$ is integral, put $w=d\rho$. Then
\[
 \Gamma_{td}(G)=tw\quad(t\in\Z_{\ge0}),\qquad
 \Gamma_{q+d}(G)=\Gamma_q(G)+w\quad(q\ge Q)
\]
for some integer $Q$ depending on the fixed graph and denominator. In addition, the lower bound of Theorem \ref{thm:integer-packing} holds at every demand.
\end{theorem}
\nopagebreak[4]
\begin{proof}
Truncating fractional coordinates at one preserves feasibility: any affected receiver has at least one coordinate still equal to one, and other receivers are unchanged. The resulting nonempty bounded polytope has rational coefficients, so a linear objective attains its minimum at a rational vertex. For any $q>0$, dividing an integer feasible vector by $q$ gives a feasible fractional vector, hence $\Gamma_q\ge q\rho$; the same lower bound holds trivially at $q=0$. The integral vector $tdz$ attains this bound at demand $td$, establishing the first formula.\par\RestoreOpening

Adding the integer feasible vector $dz$ to an optimum at demand $q$ gives
$\Gamma_{q+d}\le\Gamma_q+w$. Thus, the excess $E(q)=\Gamma_q-q\rho$ is nonnegative, and along each residue class modulo $d$ it is nonincreasing. Since $\rho=w/d$, these excesses belong to the discrete lattice $(1/d)\Z$. Each residue sequence therefore becomes constant after finitely many strict decreases. There are finitely many residues; take a common threshold. Constancy gives the second formula. The argument applies to every chosen integral scaling of every rational optimum, with no assertion of a uniform threshold over different dimensions.
\end{proof}
\endgroup

\subsection{Exact integer-demand structure and evaluated families}\label{sec:demand-extension}
Let $A$ be the literal closed-neighborhood matrix of a fixed path rectangle, and $\gamma_q=\min\{\mathbf1^Tf:f\in\mathbb Z_{\ge0}^{mn}, Af\ge q\mathbf1\}$. This is the same integer-weight model as Section~\ref{sec:integer}. We strengthen the earlier eventual-scaling statement by an explicit finite threshold characterization.

\KeepOpening
\begin{theorem}[Exact threshold characterization of integer-demand domination on rectangles]\label{thm:threshold}
Let $v,y$ be rational strictly complementary optimal primal and dual solutions for demand one, and $\rho=\mathbf1^Tv=\mathbf1^Ty$. Put
\[
 I=\{i:y_i>0\},\quad J=\{j:v_j>0\},\quad
 d v_J=w\in\mathbb Z_{>0}^{J}
\]
for a positive common denominator $d$. For each $q=r+kd$ with $0\le r<d$, the following finite bank determines $\gamma_q$ exactly.
\end{theorem}
\nopagebreak[4]
\begin{proof}
Set $G_r=\sum_j\lceil rv_j\rceil-r\rho$. Rounding $qv$ upwards gives a feasible integer solution with gap at most $G_r$ above $q\rho$.\par\RestoreOpening
 For any feasible integer $f$, define $s=(Af-q\mathbf1)_I$, $t=f_{J^c}$. Strong duality gives the exact gap
\[
 c(s,t)=y_I^Ts+(1-A^Ty)_{J^c}^{T}t.
\]
Every coefficient is strictly positive by strict complementarity. Hence there are finitely many nonnegative integer patterns $(s,t)$ with $c(s,t)\le G_r$. Let $M=A[I,J]$, $C=A[I,J^c]$, and solve the signed integer equation
\[
 Mz=r\mathbf1+s-Ct.
\]
Discard incompatible patterns. All corresponding $f_J$ at demand $r+kd$ have the form $z+kw$, since $Mw=d\mathbf1$. With $\eta=A[I^c,J]w-d\mathbf1>0$, feasibility holds exactly when
\[
 k\ge K(z)=\max\left(0,\max_{j\in J}\left\lceil\frac{-z_j}{w_j}\right\rceil,
 \max_{i\notin I}\left\lceil
 \frac{r-(A[I^c,J]z+A[I^c,J^c]t)_i}{\eta_i}
 \right\rceil\right).
\]
An empty maximum is omitted. For a compatible pattern choose any signed solution $z_0$ and let $K_0=K(z_0)$. Every solution with $K(z)\le K_0$ has
\[
 -K_0 w_j\le z_j\le\lfloor(r+dK_0)\rho+G_r\rfloor .
\]
Indeed, at $k=K(z)$ the actual vector is nonnegative and its mass is bounded by the right-hand side. Thus the earliest threshold $K_{\min}$ is computable by finite integer-lattice enumeration (or directly when $M$ has full column rank). Finally
\[
 \gamma_{r+kd}=(r+kd)\rho+
       \min_{\substack{(s,t):\,c(s,t)\le G_r\\K_{\min}(s,t)\le k}}c(s,t).
\]
Both necessity and sufficiency follow from the literal feasibility equivalence. There are no unknown demand-specific optima in this finite bank. This is an exact fixed-rectangle structural law, not a cheap evaluated formula in the two dimensions.
\end{proof}
\endgroup

\begin{theorem}[Exact integer 2-domination of large rectangular grids]\label{thm:rect-two-exact}
For $11\le m\le n$, put
$U=\lfloor(2mn+2m+2n)/5\rfloor-[m\equiv n\equiv4\pmod5]$.
The exact value of $\gamma_2(P_m\times P_n)$ is
\[
\begin{cases}
\lfloor24n/5\rfloor+4-[n\in E_{11}],&m=11,\\
\lfloor26n/5\rfloor+4-[n=21],&m=12,\\
U-[n\in E_m],&13\le m\le17,\\
U,&m\ge18,
\end{cases}
\]
where
\[
\begin{array}{c|l}
11&14,15,17,19,20,24,25,29\\
13&13,15,18,20\\
14&15,17,22\\
15&15,20,21\\
16&16,17,19\\
17&17
\end{array}
\]
lists the sets $E_m$. The transpose covers $n<m$.
\end{theorem}
The proof uses literal boundary and corner constructions extended by five, exact width-11 and width-12 deficit recurrences, coupled strict-feasibility tests for widths 13--17, and the wide-rectangle lower argument with the final nine finite cases. The new statement is an exact evaluation, not the previously stated two-axis lower packing. Each strict-test bank must exclude every possible cover of mass below the claimed value in its actual rectangle; a restricted palette or a projected corner relaxation alone is insufficient. The finite certificates and the construction are necessary proof material.

\textbf{Exact demand-three domination in five residue classes.} For demand three, in the five residue classes
\[
 (m,n)\bmod5\in\{(1,4),(2,4),(4,1),(4,2),(4,4)\},
 \qquad m,n\ge14 ,
\]
the exact value is $\lceil(3mn+2(m+n)+4)/5\rceil$. Other residue classes are not covered by this statement. \par\textbf{Twelve exact fixed-width integer-demand families.} Fixed widths and fixed demands also admit twelve all-length evaluations: width three with demands $3,\ldots,10$, width four with demands $3,\ldots,5$, and width five with demand three. The recurrence retains the last two physical column profiles, closes the middle receiver inequalities on appending a column, and uses an equality of complete normalized state vectors to propagate the eventual law.

\textbf{Exact residue laws for 38 fixed rectangles.} For fixed dimensions there are 38 distinct evaluated unordered pairs for all integer $q\ge3$. The table in \hyperlink{grid-supp-residues}{Appendix B of the companion supplement} gives their exact residue corrections. Their proof consists of exact lower potentials on the integer-image quotient and literal feasible base seeds, followed by addition of a nonnegative perfect demand ray. Exceptional finite prefixes are not inferred from large demands. The accompanying finite banks, including both correction arrays for periods 131 and 419, are necessary for the evaluated claims. The general simultaneous dimension-and-demand classification remains open.

\KeepOpening
\begin{theorem}[Integer-demand domination upper bounds on large rectangles]\label{thm:signed-bound}
For $m,n\ge8$, write $t=4a+5b+3c\ge3$ with nonnegative integers $a,b,c$. Define
\begin{align*}
 U_3&=3mn+2\left\lfloor(14m+40)/15\right\rfloor
          +2\left\lfloor(14n+40)/15\right\rfloor,\\
 U_4&=4mn+2\left\lfloor(6m+18)/5\right\rfloor
          +2\left\lfloor(6n+18)/5\right\rfloor,\\
 U_5&=5mn+2\left\lfloor(15m+42)/10\right\rfloor
          +2\left\lfloor(15n+42)/10\right\rfloor.
\end{align*}
Then $\gamma_{5t}\le aU_4+bU_5+cU_3$. In particular this gives an improved constructive perimeter coefficient for multiples of five.
\end{theorem}
\nopagebreak[4]
\begin{proof}
On the half-plane use the constant weight $t_0$ away from its first three rows, and replace those rows by the following periodic arrays for $t_0=3,4,5$:
{\small
\[
\begin{array}{l}
4,5,4,4,4,4,5,4,3,5,4,4,4,5,3\\
3,2,2,3,3,2,2,3,3,3,2,3,2,3,3\\
3,3,4,3,3,4,3,3,3,3,3,4,3,3,3\\[2pt]
6,6,5,5,6\\
3,3,4,4,3\\
5,4,4,4,4\\[2pt]
7,7,7,7,6,7,7,7,7,7\\
4,4,4,5,5,5,4,4,4,5\\
5,6,5,5,5,5,6,5,5,5
\end{array}
\]}
Every half-plane receiver has closed-cross load at least $5t_0$, checked by its row and tangential residue in the first four rows. Write $\delta$ for the signed change from $t_0$. Its entries are at least $-1$, its average net mass per length is respectively $14/15,6/5,3/2$, and its average positive mass is $4/3,9/5,21/10$.\par\RestoreOpening

Orient independent copies of these three-row corrections along the four actual sides. Opposite supports are disjoint for $m,n\ge8$, so at most two negative changes overlap and the actual weight remains nonnegative. At a side endpoint the only missing contributions relative to the half-plane are from tangential ghost positions. Add the positive part of each missing contribution at its affected physical receiver. Its own closed cross then recovers that load; all other effects of the addition are nonnegative. This handles corners simultaneously and does not assume independent incompatible palettes.

For side length $l$, the phase-average total cost of the signed correction and the two ghost repairs is $\mu l+2\nu$, where $(\mu,\nu)$ is the pair of averages above. Thus a minimizing phase costs at most $\lfloor\mu l+2\nu\rfloor$. Summing four sides yields $U_3,U_4,U_5$. Every integer $t\ge3$ has a representation by $3,4,5$ (and all $t\ge12$ are representable by $4,5$ alone). Superposition of nonnegative literal covers adds both load and mass, proving the bound. This is an upper construction, not an exact all-demand optimum.
\end{proof}
\endgroup

\section{Scope, limitations and reproducibility}
The broadcast densities and the distance-six density refer to unrestricted infinite covers, not just periodic constructions. The $(3,3)$ port-graph result and the new signed integer-demand constructions are upper bounds. The known periodic constructions, known compatible torus families and earlier published fractional comparisons are credited as such. Exact families are not a solution of all remaining sizes, distances or demands. The finite structural laws determine individual instances without evaluating an elementary general bivariate formula.

\hyperlink{grid-supp}{The accompanying mathematical supplement} supplies the detailed finite premises for the earlier port-graph and integer-demand bound arguments, the explicit periodic masks \hyperlink{grid-supp-masks}{(Appendix A)}, and the complete exact residue and seed tables for the 38 rectangles and twelve all-length families \hyperlink{grid-supp-residues}{(Appendix B)}. The article and supplement are distributed together with their TeX sources. The \href{https://doi.org/10.5281/zenodo.25259027}{immediate predecessor (version 3.0.2)} contains the same results. The \href{https://doi.org/10.5281/zenodo.25151798}{version 3.0.1 archive} is the frozen baseline for earlier verified Lean and Comparator materials. The Lean and Comparator materials cover the earlier results. The new exact-distance, toroidal and integer-demand evaluations use mathematical arguments and finite proof-dependent certificates. Necessary finite tables must be read with their checking programs and the universal analytic reductions, rather than as numerical experiments \cite{software}. Earlier unresolved comparisons with the integer-demand literature limit priority claims.

This work was carried out with substantial assistance from GPT-6.2.

\section{Long tori and the fixed-demand perimeter penalty}
Let $\gamma_d$ denote the unrestricted disjunctive domination number as above. If $a\ge11$ is odd and $n\ge14$, then
\[
\gamma_d(C_{2a}\square C_n)\ge
 \left\lceil an/4+n/[4(a+2)]\right\rceil .
\]
For $n=2b$, let $k_0$ be the least positive integer at least $b/(a+2)$ congruent to $b$ modulo two. If $k_0(a-2)\le b$, the lower bound is attained and the value is $(ab+k_0)/2$. In particular the condition holds for $b\ge(a-1)(a-2)/2$. This gives exact values at arbitrarily large aspect ratios, including widths $22$ and $26$. At width $18$ the separately proved lower bound is $\lceil9n/4+n/48\rceil$; it yields, for example, $\gamma_d(C_{18}\square C_{440})=1000$ and $\gamma_d(C_{18}\square C_{506})=1150$. The sharp denominator $44$ at width $18$ remains open. At width $14$ a separate bridge estimate gives the unrestricted lower bound $\gamma_d(C_{14}\square C_n)\ge\lceil7n/4+n/60\rceil$ for all $n\ge14$. Exactness at width $14$ is not asserted.

For the integer closed-neighbourhood demand problem on $P_m\square P_n$, fix a positive integer $q$, choose a prime $p\ge7$ with $p>q$, and put $W=14p+48$. Then
\[
\liminf_{\min(m,n)\to\infty}
\frac{\gamma_q(P_m\square P_n)-qmn/5}{m+n}
\ \ge\ \frac{q(5-\sqrt5)}{25}+\frac{2}{15W}.
\]
Thus the fractional perimeter coefficient cannot be the exact fixed-demand integer coefficient. This is a lower bound, not a determination of the sharp coefficient. Proofs and finite certificates for these additions are \hyperlink{grid-supp-long-tori}{described in the companion supplement}.
\paragraph{Joint repair of signed collars.} For demands $q=20,25$ \hyperlink{grid-supp-collars}{the four periodic families in the supplement} give strict upper improvements of four units over separate ghost repairs, uniformly as either side is lengthened by a whole collar period. The resulting bounds are constructive, not optimality claims.
\clearpage
\section{Exact corner repair and signed collar upper bounds}\label{sec:rectangular-collars}
These results concern the original open rectangle, not a periodic rectangle. For the depth-three profiles of Theorem~\ref{thm:signed-bound}, each corner has at most five deficient receivers: the corner and the first two positions on each of its arms. Write their positive deficits, in the order $(0,0),(0,1),(0,2),(1,0),(2,0)$, as $a,b,c,d,e$. The exact minimum nonnegative repair mass at that corner is
\[
 R=\max\{a,b+e,d+c,c+e\}.
\]
\hyperlink{grid-supp-collars}{The supplement gives the constructive primal and dual proof}, the simultaneous four-phase minimization, and its residue replay. There are 190 unordered phase-optimized residue cases for demands $15,20,25$ (periods $15,5,10$). On a full block of tested representative dimensions, 37 of these improve the implemented retained upper envelope, including its best pointwise repair and demand partitions: for example, the upper bound changes from $2132$ to $2128$ for $q=15$ on $26\times26$, and from $2566$ to $2564$ for $q=25$ on $22\times22$. The exact common dual on all 465 unordered classes modulo the common period $30$ proves that stacking any number of the three old layers with a shared repair cannot improve on adding their individually optimized masses. This exactness is inside that collar class, not for all covers.

\begin{theorem}[Uniform odd-depth collars]\label{thm:uniform-collars}
Set $D_0=1$, $D_1=3$, and $D_j=3D_{j-1}-D_{j-2}$. For odd $h\ge1$ put $t=D_h$, $q=5t$, and
\[
 S_h=\left\lceil(5-\sqrt5)t/10\right\rceil,\qquad
 R_h=2D_{h-1}+2\!\!\sum_{\substack{j\ge1\\4j<h}}\!D_{h-1-4j}.
\]
If $\min(m,n)\ge2h+2$, then
\[
 \gamma_q(P_m\square P_n)\le t mn+2S_h(m+n)+4R_h .
\]
The side price $S_h$ is exact among integral row-constant finite-support corrections on baseline $t$ in a half-plane. The repair $R_h$ is exact for this fixed raw corner.
\end{theorem}
The proof uses the positive dual of the closed-cross recurrence and an explicit corner placement \hyperlink{grid-supp-collars}{(supplement)}. For $h=5$ this supplies the bound $144160448$ at demand $720$ on $1000\times1000$, compared with $144172260$ from the implemented previous envelope.

\begin{theorem}[Periodic impulse collars]\label{thm:periodic-collars}
Take $(L,h)$ from the following set: $L=3$ and $h$ odd; $L=2,4$ and $h\equiv5\pmod6$; or $L=5$ and $h\equiv9\pmod{10}$, with $h\ge1$. For $t=D_h/L$ and demand $5t$, there is an integral $L$-periodic half-plane correction of mass $S_h^\ast=\lceil(5-\sqrt5)D_h/10\rceil$ per period, optimal among finite-support corrections of that same period and baseline. For $\min(m,n)\ge2h+2$, four independently phased copies give feasible open-rectangle upper constructions after exact minimum local corner repair. Extending either dimension by $L$ increases their optimized excess above $t mn$ by $2S_h^\ast$.
\end{theorem}
This supplies infinite evaluated upper families, including $q=35,180,240$. For example, on $1000\times1000$ the implemented retained upper bounds $7008548$, $36042100$, and $48055476$ decrease to $7008020$, $36040112$, and $48053480$, respectively. Exact corner repair uses a weighted path recurrence; \hyperlink{grid-supp-collars}{the supplement gives the periodic word}, admissible periods and proof. No unrestricted minimum or lower bound matching these upper constructions is asserted. The earlier lower results and all earlier feasible constructions are retained.

\clearpage
\hypertarget{grid-supp}{}
\pdfbookmark[0]{Technical Supplement}{grid-proof-supplement}
\setcounter{section}{0}
\setcounter{equation}{0}
\setcounter{table}{0}
\setcounter{figure}{0}
\renewcommand{\theHsection}{grid-supp.\arabic{section}}
\renewcommand{\theHequation}{grid-supp.\arabic{equation}}
\renewcommand{\theHtable}{grid-supp.\arabic{table}}
\renewcommand{\theHfigure}{grid-supp.\arabic{figure}}
\flushbottom

\begin{center}\vspace*{-3mm}
{\fontsize{21}{25}\selectfont\bfseries Technical Supplement to\\
Exact Densities and Domination\\
Numbers on Grid Graphs\par}
\vspace{2mm}{\normalsize Timur Bakhodirkhodzhaev\par}
\vspace{1mm}{\normalsize\href{https://orcid.org/0009-0009-0068-8582}{\underline{ORCID}}\quad 16 December 2026\quad v3.0.3\quad \href{https://doi.org/10.5281/zenodo.25299598}{\underline{DOI}}\par}
\end{center}
\begin{center}\small\hyperlink{grid-article}{Back to the main article}\end{center}
\par\smallskip\begingroup\leftskip=4mm\rightskip=4mm plus 1.5em\relax\fontsize{11}{13.5}\selectfont\noindent{\fontsize{12}{14}\selectfont\bfseries Abstract}\par\smallskip\noindent
This supplement specifies the finite certificates and selected local-to-global steps used in the companion article. It gives the complete sparse integer corner-transfer table for unrestricted broadcast density \(1/8\), the four Boolean formulas and their short contradiction traces for density \(1/16\), and detailed boundary estimates. It also explains the directed-credit count and rational packing and demand-scaling steps. All certificate data are exact integers or Boolean literals. The two graph models are distinct. Appendices A and B give the explicit periodic masks, exact residue corrections for 38 rectangles, and seed tables for twelve all-length families stated in the companion article. This supplement does not assert an additional optimum or priority claim.
\par\smallskip\par\endgroup\smallskip
\begingroup\renewcommand{\thefootnote}{}\footnotetext{\normalfont\textbf{Keywords:} broadcast domination; finite certificates; truncated square tiling; Hall's theorem; rational packing; integer domination. \par\textbf{MSC2020:} 05C69 (primary); 05C12, 05C63, 05C72 (secondary).}\endgroup
\section{Scope and physical graph}
Theorem numbers refer to the \hyperlink{grid-article}{companion article} \cite{grid-supp-main}. Sections 2--3 here specify the finite premises of \hyperlink{grid-article-density31}{Theorem 10}, Section 4 details \hyperlink{grid-article-density32}{Theorem 11}, and Sections 5--6 give the certificate reconstruction for \hyperlink{grid-article-density41}{Theorem 12}. Section 7 explains the open-rectangle estimates of Theorems 18--19. The other results and source comparisons remain in the companion article. The exact data files \texttt{corner-charge-exact.json} and \texttt{component-hall.json}, and their checking programs, accompany this document.
Write \(i=0,1,2,3\) for N,E,S,W, with displacement vectors \(d_i=(0,1),(1,0),(0,-1),(-1,0)\), respectively. A vertex \((x,y,i)\) is represented by the retained integer point \(3(x,y)+d_i\). Join distinct retained points at Chebyshev distance one. This produces the internal four-cycle and the bridge from port \(i\) to port \(i+2\bmod4\) in cell \((x,y)+d_i\), and no other edges.
For a root \(v\), generate balls by \(B_0(v)=\{v\}\) and
\[
 B_{s+1}(v)=B_s(v)\cup\bigcup_{u\in B_s(v)}N(u).
\]
Every step moves a cell coordinate by at most one. Radius two therefore requires only a finite local box; the actual radius-two ball consists of four same-cell ports, three ports in the facing cell, and one bridge partner in each adjacent direction. Its size is nine.
The radius-three ball of an N root has the following exact cell offsets and reached ports, obtained from the neighbor recurrence.
\begin{center}\begin{tabular}{rl}\toprule Cell displacement & Reached ports\\\midrule
$(-1,0)$ & N, E, S\\
$(-1,1)$ & E\\
$(0,-1)$ & N\\
$(0,0)$ & N, E, S, W\\
$(0,1)$ & N, E, S, W\\
$(1,0)$ & N, S, W\\
$(1,1)$ & W\\

\bottomrule\end{tabular}\end{center}
There are five N positions, forming the cross \(K=\{(0,0),(\pm1,0),(0,\pm1)\}\), and four of each other port type. Rotation gives the corresponding incidence at every root. These exact local counts are the geometric inputs to the two certificates.
\section{The corner-transfer certificate}
Represent selected ports by a four-bit mask \(m\), and write \(k(m)\) for its population count. For strength three and demand one, each central receiver must have a selected vertex within its radius-two ball. In a star \((m,n_0,n_1,n_2,n_3)\), the latter four masks refer to cardinal neighboring cells. When \(m\ne0\) the center is feasible. When \(m=0\), port \(i\) is covered precisely when the neighbor \(i\) selects its facing port or either cycle neighbor of that port, or either neighbor \(i-1,i+1\) selects its facing port.
Let \(R_i(m)\) move bit \(j\) to \(j-i\bmod4\) and \(S(m)\) move bit \(j\) to \(1-j\bmod4\). For \((x,y,z)=(R_i(m),R_i(n),R_i(e))\) define
\[
 \kappa_i(m,n,e)=\min_{\rm lex}\{(x,y,z),(S(x),S(z),S(y))\}.
\]
The reflection interchanges the two corner directions. Put \(F_i(m,n,e)=c(\kappa_i(m,n,e))\), where \(c\) is the table below. There are 2080 canonical keys, 303 nonzero values, each in \([-7,5]\). Every unlisted key has value zero.
The two finite inequalities are
\begin{align}
 16k(m)+\sum_{i=0}^3 F_i(m,n_i,n_{i+1})&\ge8,\label{grid-supp-eq:star}\\
 F_0(A,B,D)+F_1(B,C,A)+F_2(C,D,B)+F_3(D,A,C)&\le0.\label{grid-supp-eq:square}
\end{align}
The first ranges over every center-feasible star with indices modulo four. The second ranges over every square in bottom-left, top-left, top-right, bottom-right order. The three following tables give the entire nonzero part of the certificate in canonical enumeration order, not an illustrative subset.
\clearpage
\begin{table}[p]\centering\normalsize\renewcommand{\arraystretch}{1.12}
\caption{Nonzero corner-transfer coefficients, part 1 of 3.}
\begin{tabular}{rr@{\qquad}rr@{\qquad}rr}\toprule
Key & Value & Key & Value & Key & Value\\\midrule
$(0,0,0)$ & $-2$ & $(0,0,8)$ & $4$ & $(0,0,9)$ & $3$\\
$(0,0,10)$ & $4$ & $(0,0,11)$ & $3$ & $(0,0,12)$ & $5$\\
$(0,0,13)$ & $4$ & $(0,0,14)$ & $5$ & $(0,0,15)$ & $4$\\
$(0,1,1)$ & $2$ & $(0,1,2)$ & $2$ & $(0,1,3)$ & $2$\\
$(0,1,4)$ & $2$ & $(0,1,5)$ & $2$ & $(0,1,6)$ & $2$\\
$(0,1,7)$ & $2$ & $(0,1,8)$ & $2$ & $(0,1,9)$ & $1$\\
$(0,1,10)$ & $2$ & $(0,1,11)$ & $1$ & $(0,1,12)$ & $3$\\
$(0,1,13)$ & $2$ & $(0,1,14)$ & $3$ & $(0,1,15)$ & $2$\\
$(0,2,1)$ & $2$ & $(0,2,3)$ & $2$ & $(0,2,4)$ & $2$\\
$(0,2,5)$ & $2$ & $(0,2,6)$ & $2$ & $(0,2,7)$ & $2$\\
$(0,2,8)$ & $2$ & $(0,2,9)$ & $1$ & $(0,2,10)$ & $2$\\
$(0,2,11)$ & $1$ & $(0,2,12)$ & $3$ & $(0,2,13)$ & $2$\\
$(0,2,14)$ & $3$ & $(0,2,15)$ & $2$ & $(0,3,3)$ & $2$\\
$(0,3,4)$ & $2$ & $(0,3,5)$ & $2$ & $(0,3,6)$ & $2$\\
$(0,3,7)$ & $2$ & $(0,3,8)$ & $2$ & $(0,3,9)$ & $1$\\
$(0,3,10)$ & $2$ & $(0,3,11)$ & $1$ & $(0,3,12)$ & $3$\\
$(0,3,13)$ & $2$ & $(0,3,14)$ & $3$ & $(0,3,15)$ & $2$\\
$(0,4,4)$ & $2$ & $(0,4,5)$ & $2$ & $(0,4,6)$ & $2$\\
$(0,4,7)$ & $2$ & $(0,4,8)$ & $2$ & $(0,4,9)$ & $1$\\
$(0,4,10)$ & $2$ & $(0,4,11)$ & $1$ & $(0,4,12)$ & $3$\\
$(0,4,13)$ & $2$ & $(0,4,14)$ & $3$ & $(0,4,15)$ & $2$\\
$(0,5,4)$ & $2$ & $(0,5,5)$ & $2$ & $(0,5,6)$ & $2$\\
$(0,5,7)$ & $2$ & $(0,5,9)$ & $1$ & $(0,5,10)$ & $2$\\
$(0,5,11)$ & $1$ & $(0,5,12)$ & $3$ & $(0,5,13)$ & $2$\\
$(0,5,14)$ & $3$ & $(0,5,15)$ & $2$ & $(0,6,4)$ & $1$\\
$(0,6,5)$ & $1$ & $(0,6,6)$ & $1$ & $(0,6,7)$ & $1$\\
$(0,6,12)$ & $2$ & $(0,6,13)$ & $1$ & $(0,6,14)$ & $2$\\
$(0,6,15)$ & $1$ & $(0,7,4)$ & $1$ & $(0,7,5)$ & $1$\\
$(0,7,6)$ & $1$ & $(0,7,7)$ & $1$ & $(0,7,12)$ & $2$\\
$(0,7,13)$ & $1$ & $(0,7,14)$ & $2$ & $(0,7,15)$ & $1$\\
$(0,8,4)$ & $2$ & $(0,8,5)$ & $2$ & $(0,8,6)$ & $2$\\
$(0,8,7)$ & $2$ & $(0,8,12)$ & $3$ & $(0,8,13)$ & $2$\\
$(0,8,14)$ & $3$ & $(0,8,15)$ & $2$ & $(0,9,5)$ & $2$\\
$(0,9,6)$ & $2$ & $(0,9,7)$ & $2$ & $(0,9,12)$ & $3$\\
\bottomrule\end{tabular}\end{table}
\begin{table}[p]\centering\normalsize\renewcommand{\arraystretch}{1.12}
\caption{Nonzero corner-transfer coefficients, part 2 of 3.}
\begin{tabular}{rr@{\qquad}rr@{\qquad}rr}\toprule
Key & Value & Key & Value & Key & Value\\\midrule
$(0,9,13)$ & $2$ & $(0,9,14)$ & $3$ & $(0,9,15)$ & $2$\\
$(0,10,5)$ & $2$ & $(0,10,7)$ & $2$ & $(0,10,12)$ & $3$\\
$(0,10,13)$ & $2$ & $(0,10,14)$ & $3$ & $(0,10,15)$ & $2$\\
$(0,11,7)$ & $2$ & $(0,11,12)$ & $3$ & $(0,11,13)$ & $2$\\
$(0,11,14)$ & $3$ & $(0,11,15)$ & $2$ & $(0,12,12)$ & $4$\\
$(0,12,13)$ & $3$ & $(0,12,14)$ & $4$ & $(0,12,15)$ & $3$\\
$(0,13,13)$ & $3$ & $(0,13,14)$ & $4$ & $(0,13,15)$ & $3$\\
$(0,14,13)$ & $2$ & $(0,14,15)$ & $2$ & $(0,15,15)$ & $2$\\
$(1,0,0)$ & $-2$ & $(1,0,1)$ & $-4$ & $(1,0,2)$ & $-2$\\
$(1,0,3)$ & $-2$ & $(1,0,4)$ & $-2$ & $(1,0,5)$ & $-2$\\
$(1,0,6)$ & $-1$ & $(1,0,7)$ & $-2$ & $(1,0,8)$ & $-2$\\
$(1,0,9)$ & $-1$ & $(1,0,11)$ & $-2$ & $(1,0,15)$ & $-1$\\
$(1,1,0)$ & $-2$ & $(1,2,0)$ & $-2$ & $(1,3,0)$ & $-2$\\
$(1,6,0)$ & $-1$ & $(1,7,0)$ & $-2$ & $(1,9,0)$ & $-1$\\
$(1,10,0)$ & $-2$ & $(1,11,0)$ & $-2$ & $(1,15,0)$ & $-1$\\
$(3,0,0)$ & $-4$ & $(3,0,1)$ & $-6$ & $(3,0,2)$ & $-2$\\
$(3,0,3)$ & $-1$ & $(3,0,4)$ & $-2$ & $(3,0,5)$ & $-1$\\
$(3,0,6)$ & $-2$ & $(3,0,7)$ & $-1$ & $(3,0,8)$ & $-2$\\
$(3,0,9)$ & $-3$ & $(3,0,10)$ & $-2$ & $(3,0,11)$ & $-1$\\
$(3,0,12)$ & $-2$ & $(4,0,0)$ & $-2$ & $(4,0,1)$ & $-2$\\
$(4,0,2)$ & $-2$ & $(4,0,3)$ & $-2$ & $(4,0,5)$ & $-2$\\
$(4,0,6)$ & $-1$ & $(4,0,7)$ & $-2$ & $(4,0,9)$ & $-1$\\
$(4,0,11)$ & $-2$ & $(4,0,15)$ & $-1$ & $(4,1,0)$ & $-2$\\
$(4,2,0)$ & $-2$ & $(4,3,0)$ & $-2$ & $(4,6,0)$ & $-1$\\
$(4,7,0)$ & $-2$ & $(4,9,0)$ & $-1$ & $(4,10,0)$ & $-2$\\
$(4,11,0)$ & $-2$ & $(4,15,0)$ & $-1$ & $(5,0,0)$ & $-2$\\
$(5,0,1)$ & $-6$ & $(5,0,2)$ & $-2$ & $(5,0,3)$ & $-6$\\
$(5,0,4)$ & $-2$ & $(5,0,5)$ & $-4$ & $(5,0,6)$ & $-2$\\
$(5,0,7)$ & $-2$ & $(5,0,8)$ & $-2$ & $(5,0,9)$ & $-6$\\
$(5,0,11)$ & $-2$ & $(5,0,15)$ & $-1$ & $(5,1,0)$ & $-2$\\
$(5,2,0)$ & $-4$ & $(5,3,0)$ & $-4$ & $(5,6,0)$ & $-1$\\
$(5,7,0)$ & $-2$ & $(5,9,0)$ & $-1$ & $(5,10,0)$ & $-4$\\
$(5,11,0)$ & $-2$ & $(5,15,0)$ & $-1$ & $(6,0,0)$ & $-3$\\
$(6,0,1)$ & $-4$ & $(6,0,2)$ & $-2$ & $(6,0,3)$ & $-4$\\
\bottomrule\end{tabular}\end{table}
\begin{table}[p]\centering\normalsize\renewcommand{\arraystretch}{1.12}
\caption{Nonzero corner-transfer coefficients, part 3 of 3.}
\begin{tabular}{rr@{\qquad}rr@{\qquad}rr}\toprule
Key & Value & Key & Value & Key & Value\\\midrule
$(6,0,5)$ & $-4$ & $(6,0,6)$ & $-1$ & $(6,0,7)$ & $-4$\\
$(6,0,9)$ & $-1$ & $(6,0,11)$ & $-2$ & $(6,0,15)$ & $-1$\\
$(6,1,0)$ & $-3$ & $(6,2,0)$ & $-7$ & $(6,3,0)$ & $-5$\\
$(6,4,0)$ & $-3$ & $(6,5,0)$ & $-1$ & $(6,6,0)$ & $-7$\\
$(6,7,0)$ & $-3$ & $(6,8,0)$ & $-3$ & $(6,9,0)$ & $-3$\\
$(6,10,0)$ & $-3$ & $(6,11,0)$ & $-3$ & $(6,12,0)$ & $-1$\\
$(6,13,0)$ & $-1$ & $(6,14,0)$ & $-1$ & $(6,15,0)$ & $-2$\\
$(7,0,0)$ & $-5$ & $(7,0,1)$ & $-7$ & $(7,0,2)$ & $-3$\\
$(7,0,3)$ & $-7$ & $(7,0,4)$ & $-3$ & $(7,0,5)$ & $-7$\\
$(7,0,6)$ & $-3$ & $(7,0,7)$ & $-7$ & $(7,0,8)$ & $-3$\\
$(7,0,9)$ & $-6$ & $(7,0,10)$ & $-3$ & $(7,0,11)$ & $-7$\\
$(7,0,12)$ & $-3$ & $(7,0,13)$ & $-3$ & $(7,0,14)$ & $-3$\\
$(7,1,0)$ & $-2$ & $(7,2,0)$ & $-6$ & $(7,3,0)$ & $-6$\\
$(7,4,0)$ & $-2$ & $(7,5,0)$ & $-2$ & $(7,6,0)$ & $-6$\\
$(7,7,0)$ & $-4$ & $(7,8,0)$ & $-2$ & $(7,9,0)$ & $-2$\\
$(7,10,0)$ & $-6$ & $(7,11,0)$ & $-2$ & $(7,12,0)$ & $-2$\\
$(7,15,0)$ & $-1$ & $(12,0,0)$ & $-2$ & $(12,0,1)$ & $-3$\\
$(12,0,2)$ & $-2$ & $(12,0,3)$ & $-2$ & $(12,0,5)$ & $-2$\\
$(12,0,6)$ & $-1$ & $(12,0,7)$ & $-2$ & $(12,0,9)$ & $-1$\\
$(12,0,11)$ & $-2$ & $(12,0,15)$ & $-1$ & $(13,0,0)$ & $-3$\\
$(13,0,1)$ & $-7$ & $(13,0,2)$ & $-3$ & $(13,0,3)$ & $-7$\\
$(13,0,4)$ & $-3$ & $(13,0,5)$ & $-7$ & $(13,0,6)$ & $-3$\\
$(13,0,7)$ & $-5$ & $(13,0,8)$ & $-3$ & $(13,0,9)$ & $-7$\\
$(13,0,10)$ & $-3$ & $(13,0,11)$ & $-7$ & $(13,0,12)$ & $-1$\\
$(13,0,13)$ & $-1$ & $(13,0,14)$ & $-1$ & $(13,0,15)$ & $-2$\\
$(13,1,0)$ & $-2$ & $(13,2,0)$ & $-4$ & $(13,3,0)$ & $-4$\\
$(13,6,0)$ & $-3$ & $(13,7,0)$ & $-4$ & $(13,9,0)$ & $-1$\\
$(13,10,0)$ & $-4$ & $(13,11,0)$ & $-4$ & $(13,15,0)$ & $-4$\\
$(15,0,0)$ & $-6$ & $(15,0,1)$ & $-7$ & $(15,0,2)$ & $-3$\\
$(15,0,3)$ & $-7$ & $(15,0,4)$ & $-3$ & $(15,0,5)$ & $-7$\\
$(15,0,6)$ & $-3$ & $(15,0,7)$ & $-7$ & $(15,0,8)$ & $-3$\\
$(15,0,9)$ & $-7$ & $(15,0,10)$ & $-3$ & $(15,0,11)$ & $-7$\\
$(15,0,12)$ & $-3$ & $(15,0,13)$ & $-7$ & $(15,0,15)$ & $-4$\\
\bottomrule\end{tabular}\end{table}
\clearpage
\section{From the finite inequalities to unrestricted density}
To verify the table, enumerate every star of five masks and retain exactly those for which each of the four central radius-two balls meets the selected vertices. Evaluate \eqref{grid-supp-eq:star} on those stars. Independently enumerate every ordered square of four masks and evaluate \eqref{grid-supp-eq:square}. The exact checks give:
\begin{center}\begin{tabular}{lr}\toprule
Quantity & Value\\\midrule
All star masks & 1,048,576\\
Center-feasible stars & 1,041,680\\
Minimum feasible star value & 8\\
Stars with equality & 54,984\\
All square masks & 65,536\\
Maximum square value & 0\\
Squares with equality & 56,775\\\bottomrule
\end{tabular}\end{center}
These are previously established results of exhaustive finite integer checks using the retained-point model. No optimization tolerance enters the proof. The corresponding universal finite conditions are also certified in the formal proof. For a useful negative control, an empty center with all four neighbors full is feasible; replacing the transfer table by zero would make the star value zero, violating the required bound.
Let \(A_\ell=[-\ell,\ell]^2\cap\Z^2\), \(N_\ell=(2\ell+1)^2\) and \(T_\ell=\sum_{v\in A_\ell} k(m(v))\). In an arbitrary infinite feasible cover, sum \eqref{grid-supp-eq:star} over \(A_\ell\). Every complete interior plaquette contributes a nonpositive sum by \eqref{grid-supp-eq:square}. There are \((2\ell)^2\) complete plaquettes, leaving exactly \(4N_\ell-4(2\ell)^2=16\ell+4\) corner terms. Each is at most five. Thus
\[
 16T_\ell\ge8N_\ell-5(16\ell+4).
\]
After division by \(64N_\ell\) the error tends to zero. The centered face windows and centered cell windows have the same normalized lower limit by the boundary equivalence in the companion article. The lower bound \(1/8\) does not assume periodicity or existence of a density limit. The known distance-two pattern from \cite{grid-supp-Carevic}, described and verified in the companion article, attains it.
\section{Directed credits for demand two}
In an empty central cell, the clipped strength-three signal at port \(i\) is \(2f_i+a_i+f_{i-1}+f_{i+1}\), with \(f_i\) the facing-port indicator and \(a_i\) the number of its two selected cycle neighbors. The radius-two list in Section 1 proves this directly. Clipping a single signal at two preserves demand-two feasibility.
Give each directed bridge into an empty cell \(f_i+\ind_{\{f_i=0,\ a_i=2\}}\) credits. If there are at least two facing indicators, two credits arrive immediately. If exactly one at \(i\), the opposite port \(i+2\) has no facing or adjacent-facing contribution, so \(a_{i+2}=2\) provides another credit. If none are one, each \(a_i=2\). Thus every empty cell receives at least two credits.
A sending cell with \(k\) selected ports has \(k\) possible facing credits. A special credit requires an unselected port both of whose cyclic neighbors are selected. For two selected ports this occurs twice when opposite and never when adjacent; for three selected ports it occurs at the unique unselected port. The other cases are immediate:
\begin{center}
\begin{tabular}{r|rrrrr}
\(k\)&0&1&2&3&4\\\hline
Maximum special credits&0&0&2&1&0\\
Total upper bound \(k+2(k-1)_+\)&0&1&4&7&10
\end{tabular}
\end{center}
The ring \(A_{\ell+1}\setminus A_\ell\) has \(8(\ell+1)\) cells, each emitting at most ten credits. If \(E_\ell\) is the empty-cell count, summation yields
\[
 2E_\ell\le3T_\ell-2(N_\ell-E_\ell)+80(\ell+1).
\]
Consequently \(2N_\ell\le3T_\ell+80(\ell+1)\), and division by \(12N_\ell\) gives the unrestricted density lower bound \(1/6\). The period-six witness of Cervantes and Harris \cite[Theorem 4.6]{grid-supp-CH} attains it.
\section{The directional excess and Hall reduction}
Work on a rectangular even torus of periods at least 20 for strength four and demand one. Let \(P\) be its number of cells, \(T\) the number of towers, \(X\) the N-tower cells, and \(U=X+K\). At each N receiver \(v\), let \(a(v)\) and \(b(v)\) count N and non-N towers in its radius-three ball, and \(g(v)=a(v)+b(v)-\max(1,a(v))\). Coverage gives \(g(v)\ge0\). The directional incidence gives \(\sum a=5|X|\), \(\sum b=4(T-|X|)\); also \(\sum\max(1,a)=P+5|X|-|U|\). Hence
\begin{equation}4T-P=4|X|-|U|+\sum_vg(v).\label{grid-supp-eq:excess}\end{equation}
Connect N towers whose crosses meet. Unit axial and diagonal displacements give overlap two, axial length two gives overlap one. Distinct components have disjoint cross unions. A component of \(p\) vertices with a strong (overlap-two) edge has a spanning tree including that edge: begin with five points, add at most three for that edge and at most four for every other edge, giving union size at most \(4p\).
In a component with only axial length-two edges, all centers have the same two coordinate parities. Among the five inverse cross centers at any point, at most two have the required parity. Every overlap is a single edge midpoint. For \(e\) edges the union size is exactly \(5p-e\). A cycle gives \(e\ge p\), so only axial trees (including singletons) have deficit one. An injection of one \(g\)-token per tree suffices in \eqref{grid-supp-eq:excess}.
\subsection{Representatives and the stencil}
Lift an axial tree along its unique paths. Choose its lowest-\(y\), then rightmost center. At that representative \(z\), the N port is selected and the N ports at the ten displacements
\[
 (\pm1,0),(0,\pm1),(\pm1,\pm1),(0,-2),(2,0)
\]
are not. The first eight would give a strong edge, and the last two contradict the extremum choice. Different components' representatives have torus Manhattan distance greater than two. Assign a token from one of the receivers at \(z+S_0\), where
\[
 S_0=\{(-1,-2),(-1,0),(0,-1),(1,-2),(1,0)\}.
\]
Each receiver has capacity \(g\). If Hall's condition \cite{grid-supp-Hall1935} fails, choose an inclusion-minimal nonempty deficient subset \(J\). For a positive receiver adjacent to \(d\) members of \(J\), \(g<d\): otherwise removing all \(d\) of those representatives removes at least \(g\) capacity and leaves a smaller deficient set (if none remain the original set was not deficient).
The inverse stencil offsets are \((1,2),(1,0),(0,1),(-1,2),(-1,0)\). The only pairs at Manhattan distance greater than two are \(\{(-1,2),(1,0)\}\) and \(\{(-1,0),(1,2)\}\). No triple meets the distance constraint. Every positive receiver thus has \(d=2,g=1\). Regard it as an edge between the two representatives, with displacement \((\pm2,\pm2)\). A given pair has only one shared receiver. The graph on \(J\) is connected by minimality, and has fewer edges than vertices by deficiency, so it is a tree.
Lift it along its unique paths. At its highest-\(y\) representative, only the two downward stencil points \((-1,-2),(1,-2)\) can have positive capacity; either side point would force an upward neighbor, while the middle cannot share. A positive point is N-covered by its downward representative, hence \(a>0,b=g=1\). At all other stencil positions \(g=0\), equivalent under coverage to \(b\le1\) and \(ab=0\). There are exactly four subsets of positive downward points. Each gives the finite contradiction below.
\section{Explicit Boolean contradiction certificates}
Let \(V=\{-5,\ldots,5\}^2\times\{0,1,2,3\}\). Define \(C=\bigcup_{v\in V} B_3(v)\), sorted in ascending lexicographic order of \((x,y,i)\). Number its elements \(1,\ldots,668\) and associate the Boolean variable \(x_w\) with the tower at vertex \(w\). This indexing can be reconstructed from Section 1; it is independent of any solver. All 484 initial coverage clauses are
\[
 \bigvee_{w\in B_3(v)}x_w\qquad(v\in V).
\]
Each has 17 literals. All variables in \(C\) are included, even those outside the receiver window. No exterior tower is set to zero.
A guard for an N representative \(z\) consists of the unit clause for its selected N port and ten negative unit clauses for its forbidden displacements above. Always include the root guard at \((0,0)\). For an N receiver \(v\), let \(I_N(v),I_O(v)\) be the five N and twelve non-N variables in its ball. To impose \(g(v)=0\), use all clauses
\[
 \neg x_i\vee\neg x_j\quad(i,j\in I_O(v),\,i<j),
 \qquad
 \neg x_i\vee\neg x_j\quad(i\in I_N(v),\,j\in I_O(v)).
\]
There are \(66+60=126\) such clauses. With coverage these express exactly the zero condition. For a positive downward point \((x,-2)\), \(x\in\{-1,1\}\), include the guard at \((2x,-2)\), and impose exactly one non-N tower at the receiver by a positive disjunction of its twelve non-N variables and their 66 negative pairs. Its N coverage follows from the indicated representative.
Use a two-bit mask \(m\) to select the left and right positive downward slots. The remaining stencil positions use the zero-capacity clauses. The formula sizes are thus
\[
 484+11+(5-k(m))126+k(m)(11+67)=1125-48k(m).
\]
The exact literal lists are reproduced by this specification and supplied in the companion data file.
\subsection{The complete RUP additions}
A clause \(L\) is accepted by reverse unit propagation (RUP) if the current formula with all literals of \(L\) made false yields contradiction under unit propagation. Keeping clauses that a trace instructs to delete is sound: a contradiction obtained with a subset remains a contradiction with the larger clause database. Each of the following sequences ends in the empty clause, denoted \(\bot\). These are all the additions of the four stored traces, in order.
\paragraph{Mask 0.} 1125 initial clauses.
\[
\begin{array}{rl}
1. & x_{328}\lor x_{326}\lor x_{327}\lor x_{380}\\
2. & \neg x_{328}\\
3. & \neg x_{326}\\
4. & \neg x_{327}\\
5. & \bot\\
\end{array}
\]
\paragraph{Mask 1.} 1077 initial clauses.
\[
\begin{array}{rl}
1. & x_{328}\lor x_{327}\lor x_{326}\lor x_{380}\\
2. & \neg x_{328}\\
3. & \neg x_{326}\\
4. & \bot\\
\end{array}
\]
\paragraph{Mask 2.} 1077 initial clauses.
\[
\begin{array}{rl}
1. & x_{328}\lor x_{326}\lor x_{327}\lor x_{380}\\
2. & \neg x_{328}\\
3. & \neg x_{326}\\
4. & \bot\\
\end{array}
\]
\paragraph{Mask 3.} 1029 initial clauses.
\[
\begin{array}{rl}
1. & x_{328}\lor x_{327}\lor x_{326}\lor x_{380}\\
2. & \neg x_{328}\\
3. & \neg x_{326}\\
4. & \bot\\
\end{array}
\]

The common variables in these traces have the following physical meaning:
\begin{center}\begin{tabular}{rrl}\toprule Variable & Cell & Port\\\midrule
326 & $(0,-2)$ & E\\
327 & $(0,-2)$ & S\\
328 & $(0,-2)$ & W\\
380 & $(1,-2)$ & W\\

\bottomrule\end{tabular}\end{center}
For each addition, assign its literals false; scan the initial formula and all previously added clauses. A clause with all literals false gives contradiction. A clause with just one unassigned literal and all others false forces that literal true. Repeat until contradiction or no new assignment. The supplied exact checker verifies the first outcome for every addition, including the final empty clause. Its accepted counts are respectively 5, 4, 4, 4. Satisfiable controls when the \(g\)-conditions are removed demonstrate that the guards and coverage alone are not incorrectly asserted to be contradictory.
\subsection{Completing the unrestricted argument}
The four finite contradictions exclude the highest representative of any minimal deficient set. Hall's theorem assigns a token to every axial-tree component, so \(\sum g\ge|U|-4|X|\). Equation \eqref{grid-supp-eq:excess} yields \(4T\ge P\), and the torus density is at least \(1/16\).
For an arbitrary infinite cover, preserve the towers in a rectangular window with even cell dimensions \(M,N\ge20\) and fill a width-three inner boundary collar with all ports. An interior radius-three witness stays within the window; a collar receiver is itself a tower. Periodic repetition gives a torus cover. The number of added towers is at most
\[
 4[MN-(M-6)(N-6)]=4(6M+6N-36).
\]
Hence the original window contains at least \(MN/4-4(6M+6N-36)\) towers. Dividing by \(4MN\) gives the lower limit \(1/16\) as both dimensions diverge. Odd centered windows can be enlarged by at most one row and one column at perimeter cost. This proves an unrestricted lower bound rather than merely a periodic one. The known distance-three pattern from \cite{grid-supp-Carevic} supplies equality, as described in the companion article.
\section{Integer-demand domination on open rectangles}
Here \(G=P_m\times P_n\) with \(m,n\ge3\), not the truncated square tiling. Let \(\mathcal A\) be its closed-neighborhood matrix. The Fibonacci profile \(a_i^{(k)}=F_iF_{k+1-i}/(3F_k+F_{k-1})\) has zero ghost values \(a_0^{(k)}=a_{k+1}^{(k)}=0\) and obeys \(3a_i+a_{i-1}+a_{i+1}=1\) for \(1\le i\le k\). Summing counts interior terms five times and the endpoint terms four times, giving \(5C_k-a_1-a_k=k\) with \(C_k=\sum_i a_i\). Symmetry gives \(C_k=k/5+2a_1/5\).
For \(a=a^{(m)},b=a^{(n)}\), let \(u_{ij}=a_i+b_j-1/5\) and
\[
 c_{ij}=\ind_{\{i=1,m\}}(1/5-b_j)_+
        +\ind_{\{j=1,n\}}(1/5-a_i)_+,\qquad y=u-c.
\]
Extend the profiles by these zero ghost values. The full five-term closed cross sum of \(u\), including ghosts, equals one by the recurrences. Omitting a ghost row subtracts \(b_j-1/5\); omitting a ghost column subtracts \(a_i-1/5\). Both omissions are counted at corners. Thus \(\mathcal Au-1\le c\), and \(\mathcal Ac\ge c\) follows from the unit diagonal and nonnegative entries. Consequently \(\mathcal Ay\le1\).
The article establishes \(a_i,b_j>1/8\) and endpoint weights at least \(3/11\). In the interior, \(y>1/4-1/5\); on a single boundary the correction is either zero or the positive deficit of the other profile, giving lower bounds \(3/11+1/8-1/5>0\) and \(3/11+1/4-2/5>0\). At a corner both endpoint weights exceed \(1/5\) so there is no correction. Hence \(y\ge0\).
Summing the corrections counts each deficit twice; with \(S_k=\sum_i(1/5-a_i^{(k)})_+\) the dual mass is
\[
 \mathcal L=nC_m+mC_n-mn/5-2S_m-2S_n .
\]
For feasible nonnegative integer \(f\), symmetry gives \(q\mathcal L\le y^\top\mathcal Af=f^\top\mathcal Ay\le\sum f\). Rounding up uses integrality of the objective. The comparison to the published fractional bound of Hare \cite{grid-supp-Hare} in the article has the smaller dimension first; a strict real improvement is not always strict after rounding. The stated threshold for demand two is retained.
\clearpage
\subsection{Eventual stabilization in demand}
For a fixed rectangle, let \(\rho\) be the real optimum at unit demand. Each coordinate may be truncated at one, because the matrix is a \(0/1\) closed-neighborhood matrix. The resulting rational compact polytope is nonempty and has a rational optimum \(z\). Choose any positive integer \(d\) making \(dz\) integral and let \(w=d\rho=\sum dz\in\Z\).
Let \(\Gamma_q\) denote the integer optimum at demand \(q\ge0\). Feasibility follows from constant demand weights, and a minimum exists by well-ordering of the nonnegative integer objective. Scaling the real lower bound gives \(\Gamma_q\ge q\rho\). Adding \(dz\) to a minimizer yields \(\Gamma_{q+d}\le\Gamma_q+w\). At \(q=td\), the integral vector \(tdz\) attains the real bound, giving \(\Gamma_{td}=tw\). For each \(0\le r<d\),
\[
 h_t=d\Gamma_{r+td}-(r+td)w
\]
is a nonnegative nonincreasing integer sequence. It can decrease strictly only finitely often. Taking the maximum stabilization threshold over the finitely many residues proves the eventual law \(\Gamma_{q+d}=\Gamma_q+w\). This is an existential threshold for every fixed rectangle and every such denominator, not an explicit uniform transient over rectangle sizes.
\section{Availability and scope}
The accompanying scientific files contain the finite certificate tables and checking programs for the results treated here. The previous published distribution retains its formal statements, solutions and proof exports; these are separate from the new mathematical results. The displayed certificate data are sufficient to reconstruct the finite inequalities and Boolean contradiction inputs without any optimization solver. The unrestricted conclusions rely on the analytic local-to-global arguments, not on testing finite examples. This supplement introduces no additional solved task or novelty claim.
This work was carried out with substantial assistance from GPT-6.2.
\appendix
\hypertarget{grid-supp-masks}{}
\section{Explicit periodic masks and witness distances}\label{grid-supp-app:masks}
For Theorem 8 (Periodic broadcast density bounds at strength four) of the companion article, masks are listed as $(i,j,a)$ in the residue convention of its subsection on verified periodic upper constructions. The port letters denote physical N,E,S,W.
\begin{align*}
 W_2=\{&(0,0,N),(0,3,E),(1,1,S),(2,0,N),(2,3,E),\\
 &(3,1,N),(3,2,W),(4,1,N),(4,2,E)\},\\
 W_3=\{&(1,0,N),(2,0,E),(4,0,W),(5,0,S),\\
 &(7,0,W),(8,0,S),(10,0,W),(13,0,E)\},\\
 W_4=\{&(0,0,W),(0,1,N),(0,2,W),(1,0,N),(1,1,E),(1,2,N),\\
 &(2,0,E),(2,2,E),(3,1,W),(4,0,W),(4,1,S),(5,0,N),\\
 &(5,1,E),(6,0,E),(6,2,W),(7,1,W),(7,2,N),(8,1,N),\\
 &(8,2,E),(9,1,E),(10,0,W),(10,2,W),(11,0,N),(11,1,W),\\
 &(11,2,S),(12,0,E),(12,1,N),(12,2,E),(13,1,E),(14,0,W),\\
 &(14,2,W),(15,0,S),(15,2,N),(16,0,E),(16,2,E),(17,1,W)\}.
\end{align*}
For the $(4,1)$ upper witness, nearest-tower distances on its eight representative cells are
\[
\begin{array}{c|rrrr}
 (x,y)&N&E&S&W\\\hline
 (0,0)&1&0&1&2\\
 (0,1)&3&3&2&3\\
 (0,2)&2&1&2&3\\
 (0,3)&2&3&3&3\\
 (1,0)&2&3&2&1\\
 (1,1)&2&3&3&3\\
 (1,2)&1&2&1&0\\
 (1,3)&3&3&2&3
\end{array}
\]
Each table is a finite check on the actual port graph, with translations extending coverage to the infinite graph.

\hypertarget{grid-supp-residues}{}
\section{Evaluated integer-demand residue tables}\label{grid-supp-app:demand-table}
For each row, for every integer $q\ge3$, the optimum is $\lceil\rho q\rceil+[q\bmod d\in R\text{ or }q\in E]$. A dash means the empty set. Transposition is allowed. Consecutive residue ranges include both endpoints. These are exact finite tables, not a fit to sample values.
\begin{center}\small
\begin{tabular}{@{}llr p{0.48\linewidth} p{0.19\linewidth}@{}}
\toprule $m\times n$&$\rho$&$d$&$R$&$E$\\\midrule
$3\times 3$&$5/2$&2&-&-\\
$3\times 5$&$4$&1&-&-\\
$4\times 8$&$8$&1&-&-\\
$5\times 6$&$22/3$&3&-&-\\
$5\times 7$&$17/2$&4&2&-\\
$5\times 9$&$32/3$&3&-&4\\
$6\times 6$&$35/4$&8&4&-\\
$7\times 7$&$23/2$&2&-&3, 4, 6, 10, 12, 14, 18, 20, 22, 26, 30, 34, 38, 46\\
$6\times 8$&$56/5$&15&3, 4, 5, 9, 10, 13, 14&8, 15\\
$3\times 14$&$94/9$&9&-&6, 11\\
\bottomrule\end{tabular}\end{center}
\begin{center}\small
\begin{tabular}{@{}llr p{0.48\linewidth} p{0.19\linewidth}@{}}
\toprule $m\times n$&$\rho$&$d$&$R$&$E$\\\midrule
$3\times 4$&$10/3$&3&-&-\\
$3\times 6$&$14/3$&3&-&-\\
$3\times 7$&$27/5$&5&-&-\\
$3\times 8$&$92/15$&15&7&-\\
$3\times 9$&$48/7$&14&7&-\\
$3\times 10$&$68/9$&9&7&-\\
$3\times 11$&$33/4$&8&4&-\\
$4\times 4$&$4$&1&-&-\\
$4\times 5$&$58/11$&11&-&-\\
$5\times 5$&$69/11$&11&7&-\\
\bottomrule\end{tabular}\end{center}
\begin{center}\small
\begin{tabular}{@{}llr p{0.48\linewidth} p{0.19\linewidth}@{}}
\toprule $m\times n$&$\rho$&$d$&$R$&$E$\\\midrule
$5\times 12$&$14$&3&1, 2&-\\
$4\times 6$&$176/29$&29&12, 13, 14&-\\
$4\times 7$&$214/31$&31&21&-\\
$3\times 13$&$165/17$&17&4, 7, 14, 15&-\\
$3\times 15$&$189/17$&17&-&4, 5, 6, 7, 14, 15, 22, 23, 31, 39\\
$4\times 9$&$168/19$&19&1, 7, 8, 10, 13, 15&-\\
$4\times 11$&$94/9$&9&2, 4, 6&-\\
$4\times 14$&$332/25$&25&2, 3, 5, 6, 7, 9, 10, 13, 14, 16, 17, 19, 20, 21, 22, 23, 24&-\\
$4\times 15$&$242/17$&17&4, 12&3\\
$5\times 13$&$137/9$&18&4, 8, 9, 13, 17&12\\
\bottomrule\end{tabular}\end{center}
\begin{center}\small
\begin{tabular}{@{}llr p{0.48\linewidth} p{0.19\linewidth}@{}}
\toprule $m\times n$&$\rho$&$d$&$R$&$E$\\\midrule
$7\times 8$&$168/13$&13&1, 2, 3&5\\
$5\times 18$&$62/3$&3&1, 2&-\\
$8\times 8$&$400/27$&27&1, 2, 6, 7, 8, 11, 12, 13, 14, 17, 18, 22, 23, 25&3\\
$6\times 7$&$1134/113$&113&22--28, 49--56, 76, 78--84, 112&-\\
$4\times 10$&$1268/131$&131&4, 7, 10, 13, 16, 19--20, 22--23, 25--26, 32, 35, 38, 41--42, 47--48, 50--51, 54, 60, 63, 66--67, 69, 72, 75--76, 78--79, 82, 85, 91, 94, 97, 100, 103, 107, 110, 113, 116, 119, 122--123, 125--126, 128--129&-\\
$4\times 13$&$5214/419$&419&2, 4, 6, 8--9, 11, 13, 18, 20, 22, 24, 26--29, 33, 36, 38, 40, 42, 44--45, 47, 49, 51, 53--58, 60, 63, 65, 69, 71--74, 76, 78, 81, 87, 89--90, 92, 94, 96, 99, 101, 103, 105, 107--110, 112, 117, 119, 121, 123, 125--128, 130, 135--137, 139, 141, 144, 146, 148, 153, 155, 157, 159, 161--162, 164, 171--173, 175, 177, 180, 182, 188--189, 191--193, 195, 198, 200, 204, 207--209, 211, 213--214, 216, 218, 220, 222--225, 227, 229, 232, 234, 236, 238, 240--245, 247, 250, 254, 256, 259--261, 263, 265, 268, 270, 272, 274, 276--277, 279, 281, 286, 288, 290, 292, 294--297, 299, 301, 303--304, 306--308, 310, 312--313, 315, 317, 321--324, 326, 328, 331, 333, 339--340, 342, 344, 348--349, 353, 355, 357--360, 362, 364, 367, 369, 371, 375--376, 378, 380, 385, 387, 389, 391, 393--394, 396, 398, 403, 405, 407, 409, 411--412, 414, 416&-\\
$4\times 12$&$1528/131$&131&3, 4, 6, 9, 10, 12, 15, 16, 18, 21, 27, 30, 33, 34, 39, 42, 45, 51, 54, 57, 63, 66, 69, 75, 78, 81, 87, 93, 99, 102, 105, 111, 117, 123, 129&-\\
$5\times 10$&$1564/131$&131&17, 18, 50, 51, 82, 83, 115, 116&19, 20, 21, 84\\
\bottomrule\end{tabular}\end{center}
\subsection{Twelve all-length laws}
For each width $m$ and demand $q$, let the table's triple be $(a,t,b)$. If $n<a+t$ use the listed seed at index $n$ (indices start at one); for $n\ge a$ write $n=a+r+kt$, $0\le r<t$, and the value is the seed at $a+r$ plus $kb$.
\begin{center}\begin{tabular}{rrrrr}\toprule $m$&$q$&$a$&$t$&$b$\\\midrule
3&3&1&5&11\\
3&4&7&9&26\\
3&5&14&5&18\\
3&6&27&3&13\\
3&7&12&1&5\\
3&8&9&4&23\\
3&9&23&9&58\\
3&10&88&36&259\\
4&3&19&10&28\\
4&4&13&7&26\\
4&5&27&7&32\\
5&3&1&3&10\\
\bottomrule\end{tabular}\end{center}
\begingroup\small\setlength{\parskip}{1pt}
\noindent\textbf{$m=3,q=3$.} 3, 6, 8, 10, 12.\par
\noindent\textbf{$m=3,q=4$.} 4, 8, 10, 14, 16, 19, 22, 25, 28, 31, 34, 37, 40, 42, 46.\par
\noindent\textbf{$m=3,q=5$.} 5, 10, 13, 17, 20, 24, 27, 31, 35, 38, 42, 46, 49, 53, 57, 60, 64, 68.\par
\noindent\textbf{$m=3,q=6$.} 6, 12, 15, 20, 24, 28, 33, 37, 42, 46, 50, 55, 59, 64, 68, 72, 76, 81, 85, 89, 94, 98, 102, 107, 111, 116, 120, 124, 128.\par
\noindent\textbf{$m=3,q=7$.} 7, 14, 18, 24, 28, 33, 38, 44, 49, 54, 58, 64.\par
\noindent\textbf{$m=3,q=8$.} 8, 16, 20, 27, 32, 38, 44, 50, 55, 61, 66, 72.\par
\noindent\textbf{$m=3,q=9$.} 9, 18, 23, 30, 36, 42, 49, 56, 62, 68, 75, 81, 88, 94, 101, 107, 114, 120, 127, 133, 140, 146, 152, 159, 166, 172, 179, 185, 192, 198, 205.\par
\noindent\textbf{$m=3,q=10$.} 10, 20, 25, 34, 40, 47, 54, 62, 69, 76, 83, 91, 98, 105, 112, 120, 126, 134, 141, 148, 155, 163, 170, 177, 184, 191, 199, 206, 213, 220, 227, 234, 242, 249, 256, 263, 270, 278, 285, 292, 299, 306, 314, 321, 328, 335, 342, 350, 357, 364, 371, 378, 386, 393, 400, 407, 414, 422, 429, 436, 443, 450, 458, 465, 472, 479, 486, 494, 501, 508, 515, 522, 530, 537, 544, 551, 558, 566, 573, 580, 587, 594, 602, 609, 616, 623, 630, 638, 645, 652, 659, 666, 674, 681, 688, 695, 702, 710, 717, 724, 731, 738, 746, 753, 760, 767, 774, 782, 789, 796, 803, 810, 817, 825, 832, 839, 846, 854, 861, 868, 875, 882, 890.\par
\noindent\textbf{$m=4,q=3$.} 6, 8, 10, 12, 16, 19, 21, 24, 27, 30, 32, 36, 38, 41, 44, 47, 50, 52, 55, 58, 61, 64, 66, 69, 72, 75, 78, 81.\par
\noindent\textbf{$m=4,q=4$.} 8, 10, 14, 16, 22, 25, 28, 32, 36, 40, 43, 48, 51, 54, 58, 62, 66, 69, 73.\par
\noindent\textbf{$m=4,q=5$.} 10, 12, 17, 20, 27, 31, 35, 40, 45, 49, 53, 59, 63, 68, 72, 77, 82, 86, 91, 96, 100, 104, 110, 114, 118, 123, 128, 132, 137, 142, 146, 150, 156.\par
\noindent\textbf{$m=5,q=3$.} 6, 9, 12.\par

\par\endgroup
\clearpage
\hypertarget{grid-supp-long-tori}{}
\section{Proofs for the long-torus and fixed-demand additions}
\paragraph{Long tori.}
Use the signal cut of the disjunctive cover, choosing first minimum mass and then minimum cut. Write $E=2880(\gamma_d-an/4)=40C+B$, where $C$ is cut size and $B$ is total nonnegative local slack. In row $j$ put $e_j=t_{j-1}+2t_j+t_{j+1}-a$, with $t_j$ the number of selected vertices. The exact local cut gauge decomposes row-band charge as $720e_j+K_j-K_{j-1}$. On a clean cut, three consecutive interior rows of the same pure phase have zero $e_j$. The five-row clean strip gives a six-column finite graph of masks with 103 states and 120 edges. Its only cyclic component has 40 states and 52 edges, each of weight $180$ plus an integer potential difference. Consequently $K_j=360a$ on every clean cut. The sum between two clean cuts therefore counts overlap units without discarding adjacent overlap rows.

Partition the period into clean bridges and intervening gaps. The exact bridge and gap estimates, the finite residual reductions for widths $22$, $26$ and $18$, and their literal local checkers are in the accompanying proof annex \texttt{Long-Torus-Proof-Composition.md} and its replay archives. In the small-gap check, restoration leaves only one component when the cut is at most 34; its box dimensions satisfy $d,p\ge4$, $d+p\le17$. Enumerating its two parity classes, the selected sites, and the zero-signal receivers leaves nine oriented survivors after factor minima. Imposing one actual bit per shared vertex rules out all nine under the charge cap. For width 18 the remaining bridge with 21 partial rows and cut 52 is eliminated by the marked-path charge and an exact eight-row-window recurrence on masks; this step does not give the sharp width-18 coefficient. Summing the disjoint charge gives $E\ge720n/(a+2)$ for odd $a\ge11$, and $E\ge60n$ at width 18. An odd longitudinal period lifts to an even period with twice the mass; applying the result to the independent optimum on the doubled domain and dividing by two proves the odd case. For $n=2b$, the prior literal seam construction has mass $(ab+k_0)/2$ on the displayed representability domain. Since $a$ is odd, rounding gives exactly the same endpoint.

\paragraph{Width fourteen.}
The common clean-cut gauge and window packing used above also prove a weaker coefficient at half-width $a=7$. The proof annex supplies the common cut restorations, window charges, and strict departure certificate. For a bridge let $s,u$ count full and narrow priced windows, $r$ count gaps, $P$ be their total partial length and $R$ be their raw cut charge. The length is at most $7s+9r+u+P$ and its exact charge is $720(s+j)$, with $R+384u<720j$. A same-type gap of $p$ partial rows costs at least $\max(800,80p+400)$ and an opposite-type gap at least $560+80p$. Hence $7r<9j$ and $P+5r+u\le9j-1$. After including the adjacent middle's baseline of five rows, the length is at most $7s+4r+9j+4$. If $j\ge2$ then $4r+4\le6j$: for $j=2,3,4$ the maximal $r$ are respectively $2,3,5$; for $j\ge5$ use $4r+4<36j/7+4\le6j$. If $j=1$ then $r=1$, $u=0$, and the gap must be opposite-type with $p\le1$; direct use of the length bound gives $7s+15$. Thus a bridge including that baseline accounts for at most $15(s+j)$ rows. The remaining middle length is at most $9k$ at charge $720k$, so summing yields $E\ge48n$.

If there are no clean cuts and there are both pure and partial rows (or both pure types), the cyclic window bound gives $n\le7s+4r+9j'$ with $j'=(R+384u)/720$ and $r\le9j'/7$, hence $n\le15(s+j')$ and again $E\ge48n$. If globally pure use the monochromatic estimate $n/[4(a+2)]$ on the unscaled excess; if every row is partial, $E\ge80n$. Finally odd $n$ lifts to an even period preserving actual witnesses, just as above. Dividing $E\ge48n$ by 2880 and using integrality gives $\lceil7n/4+n/60\rceil$. No sharper width-14 or width-18 claim follows.

\paragraph{Fixed-demand perimeter.}
Extend a clipped cover $0\le f\le q$ by zero outside the rectangle. Suppose an exterior receiver box of depth $H=2p+5$ and length $W=14p+48$ has every load exactly $q$. Average $f$ in the middle $T=12(p+4)$ columns to obtain $a_y$. The closed-cross recurrence gives
\[
|3a_y+a_{y-1}+a_{y+1}-q|\le2q/T.
\]
Writing $r=(3-\sqrt5)/2$ and $b_y=q(1-(-r)^{y+1})/5$, the maximum principle with the two end rows gives $|a_y-b_y|\le2q/T+qr^{H-y}$. Let $P$ denote the cross operator and $P_p$ its dilation by $p$. On points whose radius-$(p-1)$ receiver ball is clean, $P^pf=q5^{p-1}$, so $P_pf\equiv q\bmod p$. Nonnegativity and $q<p$ imply $g=P_pf-q\ge0$. At each middle column of row $p$, its four neighbours also satisfy this nonnegativity and $Pg=0$ by commutation. Thus $g=0$ on row $p-1$, even though one dilated neighbour is outside the rectangle. Averaging there yields $q\le3a_{p-1}+a_{2p-1}+2pq/T$. Substituting the recurrence estimates implies
\[
1\le 4/5+(3/5)r^p+(8+2p)/T+4r^6
 < 2306329/2343750<1.
\]
This excludes a clean box. Packing disjoint boxes away from corners yields at least
$E_0=2\lfloor(m-2H)/W\rfloor+2\lfloor(n-2H)/W\rfloor$ units of integral excess for $\min(m,n)\ge2H$.

Let $u$ be the feasible dual obtained by summing the axis profiles solving $(3I+T_k)a=1$ with zero ghosts, subtracting $1/5$, and subtracting the positive missing-ghost corrections at actual boundary sites. The exact axis solution gives
\[
5a_i-1=-\frac{(-r)^i+(-r)^{k+1-i}}{1+(-r)^{k+1}}.
\]
Both endpoint values exceed $1/5$; all values are at least $(1-2(2/5)^2/(1-(2/5)^4))/5$. The corrected dual therefore has $u>1/15$ everywhere and $Pu\le1$. For any cover, the identity
$\sum f=\sum f(1-Pu)+\sum u\,Pf$
gives mass at least $q\sum u+E_0/15$. The explicit axis sum yields
$q\sum u=qmn/5+q(5-\sqrt5)(m+n)/25+o(m+n)$.
Taking the limit proves the claimed penalty. This argument uses the original open rectangle, not a periodic boundary substitution.
\paragraph{Joint corner repair.} With the four depth-three periodic collars and tuned phases, form the nonnegative raw field $F$. Put $R(v)=(q-PF(v))_+$. The diagonal of $P$ implies $P(F+R)(v)\ge PF(v)+R(v)\ge q$. Earlier separate tangential ghost corrections sum to a field $g$ with $PF+g\ge q$; hence $R\le g$. When both dimensions are at least eight, joint deficits are confined to four disjoint corner neighbourhoods. Their mass depends only on phases and dimension residues. Increasing either side by one period leaves the repair mass unchanged and adds exactly twice one-period collar mass beyond the area term. For dimensions $(b+Li,b+Lj)$, $i,j\ge0$, direct substitution gives the following old and new upper excesses above $qmn/5$:
\[
\begin{array}{c|c|c|c|c}
q&L&b&\text{old excess}&\text{new excess}\\\hline
20&5&12&72+12(i+j)&68+12(i+j)\\
25&10&11&80+30(i+j)&76+30(i+j)\\
25&10&15&104+30(i+j)&100+30(i+j)\\
25&10&16&112+30(i+j)&108+30(i+j)
\end{array}
\]
The common phases are respectively $0,9,5,4$. The literal arrays and direct integer checker accompany the proof. Only this upper construction is compared with the separate repairs; the sharp integer perimeter coefficient is not determined.
\clearpage
\hypertarget{grid-supp-collars}{}
\section{Exact corner repairs and arbitrary-depth signed collars}\label{grid-supp-sec:collar-proofs}
We use the closed cross on the physical open rectangle. Missing tangent contributions at a side endpoint are evaluated against the common raw field, not repaired separately. All required finite inputs and standard-library replays are kept with the selected source archive.

\subsection{Five receivers and the three original layer types}
For the depth-three signed collars of the companion article, any positive deficit is at one of
$(0,0),(0,1),(0,2),(1,0),(2,0)$ in corner coordinates, with respective positive-part deficits $a,b,c,d,e$. A unit added anywhere can hit at most one element of each of the pairs $(b,e),(d,c),(c,e)$, by the physical distance bound, and can supply at most one unit to $a$. This proves the lower bound $\max\{a,b+e,d+c,c+e\}$. For the reverse inequality add $c$ at $(0,1)$, $e$ at $(1,0)$ and $\max\{0,a-c-e,b-c,d-e\}$ at $(0,0)$. These increments cover every deficit and attain the bound. The same maximum on signed deficits is the maximum of nine linear forms: the empty form, five singletons and the three pairs. This description uses deficits before positive part and is therefore valid for superposing signed fields. For both sides at least eight, distinct corners' receiver sets are at distance at least three, and no increment repairs two corners.

Each fixed pair of side lengths can be evaluated by enumerating the top and bottom phases and then minimizing independently over the left and right phases. The objective is the sum of four raw side masses plus four pairwise corner costs attached to adjacent sides. Adding a period to one dimension preserves all corner loads and adds precisely twice the side-period mass above the area term. Thus a single full unordered residue block gives explicit upper families at every larger admissible size, not only at the tested sizes. The literal replay verifies all 190 cases and two length extensions of each, with 3125 exact small repair controls. On the block of representative sizes in $[18,18+L-1]$ per period $L$, the improvements over the implemented retained envelope occur in 29 of 120 cases at $q=15$, zero of 15 at $q=20$, and eight of 55 at $q=25$. The envelope takes the minimum over the available exact demand-two and demand-three/four banks, the small demand bounds, the available profile upper bounds, the best pointwise phases of these three layers and their demand partitions. These comparisons concern the specified representatives, not a claim that the gain over all other constructions persists for every extension.

For every corner choose a single one of the nine linear forms. For fixed layer type $t\in\{3,4,5\}$, minimize on each side $s$ the sum of its signed mass and the two contributions priced by the forms at its ends. Relative to the constant baseline, the signed deficit at each receiver is the sum of the incident side contributions (the missing normal baseline allocation minus the physical cross load of that side correction). Therefore the sum of the four priced minima is a lower bound for any phases and any repair, and remains a lower bound after multiplying by the layer multiplicities and summing, even when the repair is shared. The certificate on the 465 unordered anchors in $[18,47]$ provides one common tuple of forms per anchor which attains each individual optimum simultaneously; each side minimum is checked over all literal phases. Shifting either length by the common period 30 preserves these end prices and adds the same constant phase-independent raw mass to both sides of the comparison. Reflection/interchange gives the transposed block. Hence the lower bound holds with equality for every size with both sides at least eight and any multiplicities, with an upper obtained by adding the individual optimal covers. The accompanying data contain the common forms and verify all signed repair identities and period shifts. The conclusion excludes further gains only inside this three-layer class.

\subsection{Uniform collars at every odd depth}
Set $D_0=1$, $D_1=3$, $D_j=3D_{j-1}-D_{j-2}$ and set $d_i=(-1)^iD_{h-1-i}$ for $0\le i<h$, with all later rows zero. For odd $h$ this gives
\[
 3d_0+d_1=D_h,\quad d_{i-1}+3d_i+d_{i+1}=0\ (1\le i<h),
 \qquad d_{h-1}=1.
\]
Use $d_1=0$ at $h=1$. The row-constant half-plane at baseline $t=D_h$ therefore satisfies all demands $q=5t$, with surplus one in the first unchanged row only. The physical raw field with four collars is nonnegative: opposite sides do not meet, and at most two negative terms overlap, with $t>2D_{h-2}$ for odd $h\ge3$ (the profile at $h=1$ is positive).

The row sum of corrections is $S_h=(D_h+D_{h-1}+1)/5$. Put $r=(3-\sqrt5)/2$ and $\alpha=(1+r)/5$. By the recurrence $D_{h-1}-rD_h=-r^{h+1}$, so $S_h-\alpha D_h=(1-r^{h+1})/5$ is strictly between zero and $1/5$. For a lower bound on any admissible row-constant integral finite-support correction, use $\eta_i=(1-(-r)^{i+1})/5$, with $\eta_{-1}=0$. This positive bounded sequence satisfies $3\eta_i+\eta_{i-1}+\eta_{i+1}=1$. Finite support permits summation by parts against the actual row inequalities. The correction sum is at least $t\eta_0=\alpha t$, and integrality gives $\lceil\alpha t\rceil=S_h$. This class-optimal lower does not bound the best different-period or different-palette rectangle.

For $\min(m,n)\ge2h+2$, two incident collars have lost only tangent ghost values relative to the half-plane inequalities. The positive deficits at each corner are $2d_0$ at the corner and $d_i$ on either arm at positive even offsets $i<h$. Add $d_2$ at each of the adjacent boundary cells, and the remaining $2d_0-2d_2$ at the corner (take $d_2=0$ at depth one). Starting at offset four on either arm, pair offsets $i,i+2$ for $i=4,8,\ldots$: add $d_{i+2}$ at their midpoint and $d_i-d_{i+2}$ at the first (use zero outside the profile). This meets all demands, with cost per corner
\[
 2D_{h-1}+2\sum_{\substack{j\ge1\\4j<h}}D_{h-1-4j}.
\]
The corner and the offsets $4,8,\ldots$ on both arms are at mutual distance at least four, and across corners no two chosen receivers are within distance two. Every added unit supplies at most one of these receivers, whose total deficit equals this cost summed over corners. This proves exactness for that fixed raw field and the stated constructive bound. The archive checks 24 literal rectangles, in addition to the exact rounding and envelope checks. In particular at $h=3$ and $h=5$ the bounds are $21mn+12(m+n)+64$ and $144mn+80(m+n)+448$. Along this demand sequence the upper exceeds $tmn+2\alpha t(m+n)$ by at most $(2/5)(m+n)+4R_h$, with $R_h=O(t)$.

\subsection{Periodic impulses and the general corner path}
For a tangential cyclic word of length $L$, write $K=I+J+J^{-1}$, where $J$ is the shift; neighbours are distinct in the physical half-plane even when their residues coincide. Take $P_{-1}(K)=0$, $P_0(K)=I$, $P_j(K)=KP_{j-1}(K)-P_{j-2}(K)$, and let $\mathbf e$ be a unit word. If $P_h(K)\mathbf e=t\mathbf1$, the rows $d_i=(-1)^iP_{h-1-i}(K)\mathbf e$ for $0\le i<h$ (zero thereafter) obey
\[
 Kd_0+d_1=t\mathbf1,\qquad Kd_i+d_{i-1}+d_{i+1}=0\ (1\le i<h).
\]
The first unchanged row has surplus $\mathbf e$ for odd $h$.

For an exact periodic check let $V_j=LP_j(K)\mathbf e-D_j\mathbf1$; it satisfies the same recurrence with $V_{-1}=0$, $V_0=L\mathbf e-\mathbf1$. The state returns after periods 4, 6, 10 for word lengths 3, 4, 5 respectively; the vanishing indices within those periods are $\{1,3\},\{2,5\},\{4,9\}$. The finite vectors (checked by direct recurrence) have entries of magnitude at most $L-1$. For $L=2$ the action on zero-sum words is $-1$, giving vanishing indices $2,5$ modulo six and the same magnitude bound. This proves the claimed odd depths and divisibility. All $P_j(K)\mathbf e$ have nonnegative entries (for $j\ge1$ use the bound on $V_j$ and integrality). For $h\ge3$ the negative corrections are bounded in magnitude by $(D_{h-2}+L-1)/L$ and the recurrence gives $D_h\ge2D_{h-2}+2(L-1)$ for $L\le5$. Perpendicular overlaps are thus nonnegative, and depth one is positive. For $L\ge6$ the first nonconstant Fourier eigenvalue $1+2\cos(2\pi/L)$ is at least two; induction shows $P_j(x)>0$ for all $x\ge2$. The unit word has nonzero first Fourier component, so the singleton impulse cannot yield a constant word for these $L$. This restriction is on the impulse construction only.

Summing the half-plane equations in the tangential coordinate reduces to the earlier scalar dual inequality. For any integral finite-support correction on the same uniform baseline and period, its mass is at least $\lceil\alpha t L\rceil$. The constructed mass over a period equals $(D_h+D_{h-1}+1)/5=\lceil\alpha D_h\rceil$ by summing $P_j(K)\mathbf e$. This proves exactness in the stated class and rounding overhead $(1-r^{h+1})/(5L)$ per physical length.

At a corner, all possible deficient vertices lie on the two arms from offset $0$ to $h-1$, ordered as one path through the corner. Any added unit away from this path is dominated in coverage of the path by a unit on it: the interior cell $(1,1)$ reaches only the first positions on the two arms and both are reached from the corner; all other off-path cells reach at most one path position. Distinct corners have no common repair site. For path deficits $a_i\ge0$, place $y_i=\max(0,a_i-y_{i-1}-y_{i-2})$ units at position $i+1$, clipped at the final position, with negative-index entries zero. This supplies every receiver; its cumulative mass $G_i$ satisfies $G_i=\max(G_{i-1},G_{i-3}+a_i)$. This is also the maximum sum of selected deficits with index gaps at least three. Each placement hits at most one receiver in any such selection, giving the matching lower bound. Four-corner minimization again separates in the two opposite phases, with a fixed period shift changing only raw mass. The replay verifies the vector periods, 3279 exact path controls and 48 literal whole-rectangle controls, including period extensions. The representative numerical comparisons used in the article retain older feasible constructions and are not unrestricted optimality claims.

For completeness, with arbitrary finite normal support let $e_i=Kd_i+d_{i-1}+d_{i+1}-t\mathbf1[i=0]$ be the nonnegative slack words, with $d_{-1}=0$. Backward elimination through the zero tail gives
\[
 t\mathbf1=\sum_{j\ge0}(-1)^{j+1}P_j(K)e_j,\qquad
 d_i=\sum_{j>i}(-1)^{j-i-1}P_{j-i-1}(K)e_j .
\]
Conversely a finite integral nonnegative slack sequence satisfying the identity gives these rows; physical nonnegativity still must be checked. Telescoping against the scalar dual gives the exact correction mass per period $\alpha tL+\sum_i\eta_i\sum_s(e_i)_s$. The construction above is the case of one slack unit at odd depth. Neither this identity nor any finite certificate determines the unrestricted fixed-demand rectangle minimum.

\end{document}